\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,mathrsfs}

\usepackage{tikz,etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{}
\makeatother
\usepackage[hidelinks,linktocpage=true]{hyperref}
\usepackage[margin=1.15in]{geometry}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Jantzen filtrations and canonical bases in type B},
 pdfauthor={Yifeng Zhang},pdfsubject={The Bonnafe--Jacon formula and the choice of valuation},
 bookmarksnumbered=true,bookmarksopen=false}
\newcommand{\roomfor}[1]{\par
  \ifdim\pagetotal<\pagegoal
    \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
      \newpage
    \fi
  \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Oo}{\mathcal O}
\newcommand{\Aa}{\mathcal A}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\KZ}{\operatorname{KZ}}
\newcommand{\Bip}{\operatorname{Bip}}
\newcommand{\IM}{\operatorname{IM}}

\newcommand{\ord}{\operatorname{ord}}

\title[Jantzen filtrations in type B]{Jantzen filtrations and canonical bases in type $B$}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08; Secondary 05E10, 17B67, 16G99.}
\keywords{Hecke algebras, cellular algebras, Jantzen filtration, Cherednik category O, canonical bases}
\begin{document}
\begin{abstract}
The cellular forms of Bonnaf\'e and Jacon define Jantzen filtrations
for Hecke algebras of type $B$ after a discrete valuation is chosen.
Their Conjecture~C compares the resulting layer multiplicities with
the canonical basis of a level-two Fock space.
By comparing integral pairings we obtain their formula on the
original cell lattices for a single valuation in all admissible ranks
in characteristic zero, provided the root order is at least two
and the charge in the conjecture exists.
The formula holds for every compatible valuation exactly when
the specialization kernel has height one or the specialized
algebra is semisimple.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

A decomposition number records the total multiplicity of a simple module
in a specialized representation. A cellular form over a discrete
valuation ring gives a filtration. In which layers do the copies
of that simple module occur?
Bonnaf\'e and Jacon \cite[\S4.5, Conjecture~C]{BJ} ask this question
for the original cellular forms of the Hecke algebra of type $B_n$.
Their proposed answer is a polynomial from a level-two Fock space.
One feature of their setup is that the coefficient ring can have
several independent parameters. A specialization of the parameters
need not determine the orders of vanishing of the entries of a form.

Graham and Lehrer \cite{GL} recover the bilinear form from multiplication
in a cellular basis. In the Coxeter setting the bases of Kazhdan and
Lusztig \cite{KL,Lusztig} provide the relevant integral lattices.
For equal parameters the positivity results of Elias and Williamson
\cite{EW} explain much of the structure of these bases.
In type $B$ the Specht modules of Dipper, James and Murphy \cite{DJM}
and the cyclotomic $q$-Schur algebras of Dipper, James and Mathas
\cite{DJMSchur} give other integral models.
For the general representation theory see \cite{MathasBook,GeckJacon}.

The asymptotic classification of cells \cite{BI,BonnafeAsym},
Geck's relative cells \cite{GeckRelative} and the domino
correspondences of Bonnaf\'e, Geck, Iancu and Lam \cite{BGIL}
led Bonnaf\'e and Jacon to specify the basis, order and generic
labels in \cite[\S\S4.2--4.3]{BJ}. The comparison with asymptotic
Specht modules is given in \cite[Theorem~3.6]{GIP}.
In the other positive chambers the proof of the cellular and
generic-label assertions in \cite[Theorem~6.9]{ZhangSemicont}
uses Tang's results \cite{TangP,TangDomino}. Two related questions
are the description of type $B$ molecules by insertion fibres
\cite[Theorem~7.2]{ZhangDomino} and the comparison of the
two-sided preorder with recursive induction
\cite[Theorem~4.4]{ZhangOrder}. Here the two cellular assertions
and a one-way comparison of orders suffice.

Lascoux, Leclerc and Thibon \cite[\S9]{LLT} formulated the type $A$
filtration question and recorded Rouquier's test by differentiation
at~$1$. Leclerc and Thibon \cite{LT,LT2} studied the Fock-space
coefficients, and Shan \cite{Shan} proved the graded formula for
$v$-Schur algebras. For cyclotomic $v$-Schur algebras, Yvonne
\cite[Conjecture~2.13 and Remark~2.14]{Yvonne} proposed a formula
with a dominant multicharge. James and Mathas \cite{JM} proved a
cyclotomic Schur sum formula. Mathas \cite{Mathas} obtained positive
sum formulas for Specht modules, and Wada \cite{WadaJantzen} compared
individual layers under the cyclotomic Schur functor.
Suzuki \cite[Theorem~4.3.5, arXiv version]{Suzuki} proved a filtration comparison for degenerate
affine Hecke algebras of type $A$. In the setting of graded affine
Hecke algebras, Ciubotaru \cite{Ciubotaru} studies the role of a
dominant deformation direction for real central character.

Ariki and Koike \cite{AK} constructed the generic cyclotomic simple
modules. Ariki's theorem \cite{Ariki} and the Fock-space results of
Uglov and Jacon \cite{Uglov,Jacon} identify decomposition numbers
with specializations of canonical coefficients. Brundan and Kleshchev
\cite{BKBlocks,BK} identified the cyclotomic grading and its
decomposition numbers. Hu and Mathas \cite{HM} constructed homogeneous
cellular bases. Webster \cite{Webster} obtained graded canonical
coefficients by diagrammatic categorification. On the Hecke modules of classical
Gelfand models, compatible bar involutions determine canonical
bases \cite[Theorem~1.8, arXiv version]{MarbergZhang}.
Conjecture~C uses the bar on the vacuum component of Fock space,
where the charge determines the order of the nodes.

To relate the cellular form to this grading we use a highest-weight
category and a projective functor. The main precedents are the
Knizhnik--Zamolodchikov functor \cite{GGOR}, the theory of
highest-weight covers \cite{Rouquier}, Chlouveraki, Gordon and
Griffeth's comparison of cell modules and forms \cite{CGG}, and
the affine parabolic realization \cite{VV,RSVV}. The affine
filtration uses negative-level localization \cite{KT}, the geometric
construction of Jantzen layers \cite{BB,Beilinson,Shan}, and weights
of mixed Hodge modules \cite{Saito,SaitoIntro}. The comparison of
gradings uses Koszulity and parabolic Kazhdan--Lusztig polynomials
\cite{BGS,Soergel,SVV,Gruber}.

The earlier version of this paper \cite[Theorem~1.1 and
\S8]{ZhangEarlier} treats a nonintegral radial slope, constructs
valuations for each fixed rank and exhibits dependence in rank one.
Separating the order of the cellular labels from the slope of the
deformation allows integral slopes in the open charge interval.
The initial terms of the minors of a Gram matrix then allow a
single choice of valuation in all ranks. We distinguish the
existence of such a choice from validity for every choice.
In \cite[\S4.5]{BJ} the valuation ring is introduced before the
formula is stated.

Fix a finitely generated free abelian group $\Gamma$ with a
translation-invariant total order and two positive weights $a,b$.
Write $X^\gamma$ for a group-ring monomial,
$A=\ZZ[\Gamma]$ and $K=\operatorname{Frac}A$.
A rank $n\geq 1$ is \emph{admissible} if
$b\notin\{a,2a,\ldots,(n-1)a\}$, as in \cite[\S4.2]{BJ}.
The Hecke algebra has parameters $q_B=X^a$ and $Q_B=X^b$.
Let $\chi:\Gamma\to k^\times$ be a character into a
characteristic-zero field, extended to $A$, and write
\[
 P=\ker(\chi:A\to k),\qquad
 \zeta=\chi(a)^2,\qquad -\chi(b)^2=\zeta^d .
\]
Here $\zeta$ has finite order $e\geq2$ and $d$ is an integer.
Suppose that there exists an integer $p$ such that
\begin{equation*}\tag{C}\label{eq:bjcharge}
 m=d+pe,\qquad ma<b<(m+e)a,\qquad s=(m,0).
\end{equation*}
This fixes $m$ uniquely. We call a discrete valuation ring
$\mathscr V$ of $K$ \emph{compatible} if it contains $A$ and
its residue field embeds in $k$ so that the induced map on $A$
is $\chi$. In particular its maximal ideal contracts to $P$.
The height $\operatorname{ht}P$ is the supremum of the lengths
of chains of prime ideals ending at $P$.

A bipartition of $n$ is an ordered pair of partitions of total
size $n$. Let $S(\lambda)$ be the specialized Bonnaf\'e--Jacon
cell module labelled by $\lambda$, and write $D(\mu)$ for the
quotient of $S(\mu)$ by the radical of its form when this quotient
is nonzero. The $i$th Jantzen submodule $J_{\mathscr V}^i S(\lambda)$
is obtained by reducing the vectors pairing with the entire lattice
into the $i$th power of the maximal ideal, then extending scalars to $k$.
Using $[M:L]$ for composition multiplicity, set
\[
 p^{\mathscr V}_{\lambda\mu}(z)
   =\sum_{i\geq0}
   [J_{\mathscr V}^i S(\lambda)/J_{\mathscr V}^{i+1} S(\lambda):D(\mu)]z^i .
\]
Write $d^s_{\lambda\mu}(z)$ for the coefficient of the standard vector
$\lambda$ in the canonical vector $\mu$ of charge $s$ \cite[\S2]{BJ},
and $p^{\rm rad}$ for the layer polynomial on a power series deformation.
The elementary exponents are the valuations of the Gram matrix's Smith
diagonal entries. The Jantzen sum is $\sum_{i>0}[J^iS(\lambda)]$
in the Grothendieck group. An idempotent $\varepsilon$ of $B$ gives
the corner functor $M\mapsto\varepsilon M$ to $\varepsilon B\varepsilon$-modules.
In a split heredity chain we remove maximal labels first.

\begin{theorem}[Main results]\label{thm:intro}\leavevmode
\begin{enumerate}
\item Let a split highest-weight algebra over a discrete valuation
ring be finite free with split semisimple generic fibre.
Suppose the images of the generic standards under a cellular
corner functor are nonzero and correspond bijectively to the
generic cell modules with the specified labels. Assume that
one label order gives both the cellular lower ideals and the
split heredity ideals. Integral isomorphisms of the left and
right lattices identify the cellular pairing with the restricted
standard--costandard pairing. Taking the corner preserves every
term of the Jantzen filtration.
\item For the universal two-parameter basis of chamber
$r\in\ZZ_{\ge0}$, meaning $ra<b<(r+1)a$, let $m\leq r<m+e$.
On every radial deformation
\[
 q=q_B^2=\zeta(1+t),\qquad
 \rho=-Q_B^2=\zeta^m(1+t)^\theta,\qquad
 \theta\in\QQ,\quad m<\theta<m+e,
\]
the layers are semisimple and
$p^{\rm rad}_{\lambda\mu}(z)=d^s_{\lambda\mu}(z)$.
The slope $\theta$ may be integral. The formula determines all
elementary exponents of the Gram matrices and the Jantzen sum.
\item For the original data in \eqref{eq:bjcharge} there is a
single compatible $\mathscr V$ such that, in every admissible
rank and for every pair of labels with $D(\mu)\ne0$,
\[
 \boxed{\displaystyle p^{\mathscr V}_{\lambda\mu}(z)
                         =d^s_{\lambda\mu}(z).}
\]
The layers for this choice are semisimple. The assertion includes
$b=ja$ for every integer $j\geq n$.
\item For a fixed admissible rank, the boxed formula holds for every
compatible $\mathscr V$ if and only if $\operatorname{ht}P=1$
or the specialized Hecke algebra is semisimple.
If $\operatorname{ht}P\geq2$, then for each integer $h\geq1$
there is a compatible $\mathscr V_h$, with value group $\ZZ$,
for which in all admissible ranks
\[
 p^{\mathscr V_h}_{\lambda\mu}(z)=d^s_{\lambda\mu}(z^h).
\]
\end{enumerate}
\end{theorem}

After the preliminaries in Section~\ref{sec:prelim},
Section~\ref{sec:transfer} proves the transfer theorem.
Sections~\ref{sec:labels}--\ref{sec:graded} compute the affine
Jantzen character and identify the Fock coefficients.
Section~\ref{sec:mainproof} treats radial lines and arcs.
Section~\ref{sec:group} constructs the valuations and proves the criterion.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:prelim}

The labels and forms are those of \cite{BJ,ZhangSemicont}.
We present the conventions in detail since both the ordering of
the two components and the normalization of a pairing affect
individual layers. The transfer theorem, the affine localization argument and the
wedge comparison are those of \cite[Theorems~3.3, 6.3, 6.7 and~7.6]{ZhangEarlier}.
We include the proofs. In applying them we allow the chamber
and the deformation slope to vary independently. This extends
\cite[Lemmas~4.1, 4.3, Theorem~5.1 and Corollaries~8.1, 8.3]{ZhangEarlier}
to the full open charge interval. The accompanying calculations
give the elementary operations, node counts and orders of
vanishing for the examples, using the same numbering.

\subsection{Cellular modules and filtrations}
We recall the cellular-algebra convention of \cite[\S\S1--2]{GL}. For a finite free algebra
$H$ over a commutative ring $R$, a cellular datum consists of a finite poset $\Lambda$, finite
sets $M(\lambda)$, a basis $c^\lambda_{S,T}$ indexed by $\lambda\in\Lambda$ and $S,T\in
M(\lambda)$, and an $R$-linear anti-involution $*$ carrying $c^\lambda_{S,T}$ to
$c^\lambda_{T,S}$. For every algebra element $a$, multiplication on the left satisfies
\[
 a c^\lambda_{S,T}\equiv \sum_{S'} r_a(S',S)c^\lambda_{S',T}
 \pmod {H^{<\lambda}},
\]
where $H^{<\lambda}$ is the span of all basis elements with label strictly below $\lambda$,
and the coefficients do not depend on $T$. These coefficients define the left cell module on
the basis indexed by $M(\lambda)$. With this lower-ideal convention the product in the layer
labelled by $\lambda$ is
\[
 (x\otimes y)(x'\otimes y')=\beta_\lambda(y,x')x\otimes y',
\]
where $x,x'$ belong to the left cell module $S_R(\lambda)$ and $y,y'$ to its right counterpart
$S_R^{\rm r}(\lambda)$. The cellular anti-involution identifies the underlying modules of
the two factors. The radical of the form on the left is the space
of vectors pairing to zero against the whole right factor. In particular $\beta_\lambda$ is
fixed by multiplication in the given cellular layer.

A lower ideal in a partially ordered set contains every element
below any of its elements. A linear extension lists the elements
compatibly with the order. The cellular basis elements with labels in a lower ideal span a
two-sided ideal of $H$. Its successive one-label subquotients are the cellular layers with the
tensor-product multiplication just described. For a finite-length module $M$, write $[M:L]$
for the composition multiplicity of a simple module $L$. Write $\rad M$ for the intersection
of the maximal submodules, and $\rad A$ for the Jacobson radical of a finite-dimensional
algebra $A$. The Grothendieck group of a finite-length module category is the abelian group on
module classes subject to $[M]=[M']+[M'']$ for every short exact sequence $0\to M'\to M\to
M''\to0$.

For local statements let $R$ denote a discrete valuation ring
(DVR) with uniformizer $u$. Locally $K$ and $k$ denote its fraction
field and its residue field $R/(u)$, respectively. When working
over the original parameter group we use $A,K,k$ as in the
introduction. For a nonzero scalar $x\in K$, $\ord_u(x)$ is the integer $c$
such that $x/u^c$ is a unit in $R$. A normalized discrete
valuation has value group $\ZZ$. Its center on a subring of
$R$ is the contraction of the maximal ideal. A local change of
DVR with uniformizer still of value one preserves the filtration
indices in Smith bases. For an $R$-module $L$ put $L_K=K\otimes_RL$ and $L_k=k\otimes_RL$. An
$R$-lattice is a finite free $R$-submodule of a finite-dimensional $K$-space spanning that
space. A submodule of a finite free $R$-module is saturated if its quotient is torsion-free. A
square matrix with nonzero determinant over $K$ has a Smith normal form over $R$, with
diagonal entries $u^{a_j}$ up to units. The integers $a_j$ are its elementary exponents. For a
map of $K$-spaces with fixed lattices one may also allow negative exponents.

A finite free split highest-weight algebra is understood in the sense of the split
quasi-hereditary algebra convention of \cite{CPS,RSVV} and \cite[\S4.1]{Rouquier}, with
standard and costandard modules $\Delta_R(\lambda),\nabla_R(\lambda)$ indexed by a finite
poset. A split semisimple algebra over a field is a finite product of full matrix algebras
over that field. In the highest-weight order the head of $\Delta_k(\lambda)$ is $L(\lambda)$,
and its other composition factors have labels strictly below $\lambda$. A split heredity
filtration can be refined one label at a time, removing maximal labels first, with free
quotient algebras. For the corresponding quotient $C$ and a one-label split heredity ideal
$CpC$, multiplication gives
\[
 CpC \simeq Cp\otimes_R pC,\qquad pCp\simeq R.
 \tag{2.1}\label{eq:heredity}
\]
For the split heredity description see \cite[\S4.1]{Rouquier}.
In that description the label is represented by a projective
$P'$ with $\End_C(P')=R$. To obtain the displayed idempotent
model, express the identity of $P'$ as a finite sum of composites
$P'\to C\to P'$ using projectivity. At least one composite is
a unit since $R$ is local, so $P'$ is a summand $Cp$ of $C$.
The evaluation map of the split heredity ideal now gives
\eqref{eq:heredity}. The modules $Cp$ and $pC$ identify with the standard module and the
$R$-dual of the costandard module, respectively, for that label. We work with a
projective-generator model of the highest-weight category. For an idempotent $\varepsilon$ of
$A_R$, the corner algebra is $\varepsilon A_R\varepsilon$ and its corner functor on left
modules is $M\mapsto\varepsilon M$.

For an $R$-linear map $\phi:L\to M$ of finite free modules which becomes an isomorphism over
$K$, define the valuation or Jantzen filtration by
\[
 J^i_\phi(L/uL)=
 \frac{\phi^{-1}(u^iM)+uL}{uL}\qquad(i\geq0).
 \tag{2.2}\label{eq:J}
\]
For a cellular module, $\phi$ is the map to the $R$-dual of the right cell module defined by
the cellular pairing. For a standard module, it is a generator of the free rank-one module
$\Hom_{A_R}(\Delta_R(\lambda),\nabla_R(\lambda))$, given by the split heredity-layer pairing.
In a Lie-theoretic realization it is normalized to be the identity on the highest-weight line.
Changing this generator by a unit leaves the filtration unchanged. A nonunit rescaling
generally changes it. The quotient by the first positive filtration term is the corresponding
simple head for a standard module and the quotient by the cellular radical for a cell module.
By \cite[Theorem~3.4]{GL}, the nonzero cellular quotients are absolutely simple and exhaust
the isomorphism classes of simples.
The designation \emph{surviving} will mean that the corresponding
simple quotient is nonzero. In a cellular algebra over a field,
$[S(\lambda):D(\mu)]\ne0$ implies $\lambda\unlhd\mu$ for
our lower-ideal convention, and the diagonal entry of a
surviving column is one \cite[\S3]{GL}. Here $\unlhd$ denotes
the given label order. For the corner functor, its exactness
follows by applying the idempotent to the terms of an exact
sequence. An $A$-simple $L$ gives either zero or a simple
$\varepsilon A\varepsilon$-module. Moreover a nonzero image
determines $L$. Indeed the induced module
$A\varepsilon\otimes_{\varepsilon A\varepsilon}\varepsilon L$
is generated by its simple $\varepsilon$-part, so the sum of all
proper submodules has zero $\varepsilon$-part and is proper.
Its unique simple quotient is $L$.

The identification of a saturated submodule with the intersection
of its generic span and the ambient free module is used in
\cite[Proposition~6.5]{GGOR} and \cite[proof of the theorem in
\S4.4]{CGG}. Over a DVR it follows by clearing denominators in
the torsion-free quotient. For the usual cyclotomic Schur functor,
Wada \cite[Lemma~3.3 and Proposition~3.4]{WadaJantzen} identifies
the image of the Jantzen filtration and the multiplicities of the
surviving labels. An equivalence of highest-weight $R$-categories
preserves the standard Jantzen filtrations
\cite[Proposition~1.8(b)]{Shan}. The corner functor in
Section~\ref{sec:transfer} may annihilate some residual simples.

\roomfor{6}
\subsection{Type \texorpdfstring{$B$}{B} and cyclotomic Hecke algebras}\label{subsec:cellinput}
We first work with the universal algebra. Choose $n\ge1$, $e\ge2$
and $m\in\ZZ$. Set $s=(m,0)$ and
$\zeta=\exp(2\pi\mathrm i/e)$ until we change the ground field
in Section~\ref{sec:mainproof}. We make two independent choices.
\begin{equation*}\tag{P}\label{eq:choices}
 \begin{array}{lll}
 r\in\ZZ_{\ge0}, & m\le r<m+e, &
             \alpha=r+\tfrac12,\\[2pt]
 \theta\in\QQ, & m<\theta<m+e. &
 \end{array}
\end{equation*}
The integer $r$ fixes a chamber and $\alpha$ compares the contents
of boxes in that chamber. The number $\theta$ is the slope of a
deformation of the parameters. Both $\alpha$ and $\theta$ are
strictly between $m$ and $m+e$. In particular, the definition
does not require $r=\lfloor\theta\rfloor$.
We return to the given ordered group and \eqref{eq:bjcharge} in
Section~\ref{sec:group}.

A partition is a weakly decreasing finite sequence of positive integers, with trailing zeros
understood. Its size is their sum and its length is their number. Write $\Bip(n)$ for ordered
pairs of partitions whose sizes sum to $n$. For ordinary partitions of equal size, dominance
is comparison of all initial partial sums of their parts. We denote by $W(B_n)$ the signed
permutation group with simple reflections $t,s_1,\ldots,s_{n-1}$ in its usual Coxeter
presentation. The symbol $\ell$ denotes Coxeter length on Weyl groups and the number of
nonzero parts on partitions. For any integral charge $s=(s_1,s_2)$ and node $A=(i,j,p)$ (row
$i$, column $j$, component $p$), its charged content is $c_s(A)=j-i+s_p$ and its residue is
the class of that integer in $\ZZ/e\ZZ$. A standard Young tableau has strictly increasing
entries along
rows and columns. A standard bitableau is a pair of such tableaux
filled jointly with $1,\ldots,n$, each number used once. Write
$\lambda^{\rm tr}$ for the transpose, obtained by interchanging
rows and columns. For a bipartition $\lambda$ its component $p$
is denoted by $\lambda^{(p)}$.

An ordered abelian group $\Gamma$ has a translation-invariant
total order. We write $X^\gamma X^{\gamma'}=X^{\gamma+\gamma'}$
in its integral group ring. The character $\chi$ sends the monomial
$X^\gamma$ to $\chi(\gamma)$. A weight function assigns weights to
simple reflections, constant on conjugate simple reflections, and
extends additively along reduced expressions. Let $a$ be the
weight of the $s_i$ and $b$ the weight of $t$. For the universal
datum put
\[
 \Gamma_0=\ZZ a\oplus\ZZ b,\quad q_B=X^a,\quad Q_B=X^b,\quad
 A_0=\ZZ[q_B^{\pm1},Q_B^{\pm1}],\quad K_0=\QQ(q_B,Q_B).
\]
Take a total order with positive weights and
$ra<b<(r+1)a$. This universal group is used to fix the
cellular datum independently of the character of the original
group. For an order admitting $b=ja$ with $j\ge n$, it is the
asymptotic datum described below that supplies the comparison.
Write $\Hh_n$ for the type $B_n$ Hecke algebra over its coefficient
ring and $k\Hh_n$ for its specialization to $k$. In the universal
case we use generators $T_{s_i},T_t$ with roots $(q_B,-q_B^{-1})$ and $(Q_B,-Q_B^{-1})$,
respectively, over $\ZZ[q_B^{\pm1},Q_B^{\pm1}]$, together with the braid relations of
$W(B_n)$. Put $q=q_B^2$ and $\rho=-Q_B^2$ in the universal ring. The products along reduced
expressions give its standard basis $T_w$.
The bar involution inverts the parameters and sends $T_w$ to $T_{w^{-1}}^{-1}$. A domino is a
pair of edge-adjacent boxes in a Young diagram. Successive removal of boundary dominoes
leaving partition diagrams yields the $2$-core. Write $\delta_r=(r,r-1,\ldots,1)$ for the
staircase $2$-core. For a partition $\lambda$ and a length $l\geq\ell(\lambda)$ its beta
numbers are $\lambda_i+l-i$ ($1\leq i\leq l$). Separating them into the two parity classes,
subtracting the parity and dividing by two gives two beta lists, each encoding a partition
after subtraction of its staircase. Their ordered pair is the $2$-quotient $q_r$ for a
shape of core $\delta_r$. We place the even runner first for
$l\equiv r+1\pmod2$. Increasing the length by one exchanges the
runners, so at length $l\equiv r\pmod2$ the odd runner comes
first \cite[\S2.4]{ZhangSemicont}. The $2$-core and the ordered quotient determine the
partition \cite[Section~3]{BJ}. A standard domino tableau of rank $r$ records a chain of
partitions from $\delta_r$ by successive additions of one domino. The rank-$r$ insertion
correspondence identifies signed permutations with pairs of such tableaux of the same shape.
Passing along the quotient chains gives the corresponding standard bitableaux \cite{BGIL,BJ}.
Write $\lambda\unlhd_r\mu$ if
$q_r^{-1}(\lambda)$ is dominated by $q_r^{-1}(\mu)$, both
inverse images being taken with core $\delta_r$. The rank-$r$ domino correspondence followed
by the ordered two-quotient bijection labels each $w$ by a pair of standard bitableaux $(S,T)$
of the same shape. The bar-invariant Kazhdan--Lusztig (KL) element $C_w$ is normalized to have
leading term $T_w$ and strictly negative nonleading exponents in the chosen order, and
$\dagger$ is the algebra automorphism $T_s\mapsto-T_s^{-1}$. We record the two conclusions of
\cite[Theorem~6.9]{ZhangSemicont} that are needed here. They are the assertions of
\cite[\S\S4.2--4.3]{BJ} for this datum.
\begin{description}
\item[(B)] The elements $(C_w)^\dagger$ form a cellular basis with bitableau indices, the
poset $\unlhd_r$, and the anti-involution $T_w^*=T_{w^{-1}}$.
\item[(B$'$)] Over the universal fraction field the cell module with label $\lambda$ affords
the irreducible character with bipartition label $\lambda$ (the ordinary wreath-product
convention, first component for the positive coordinate character).
\end{description}
The conventions in \cite[\S\S2.4 and~2.7]{ZhangSemicont}
identify both the order of the runners and the $\dagger$ normalization.
Theorem~6.9 there allows arbitrary ordered groups with positive
noncritical weights, in particular the universal group $\Gamma_0$ above. For $n=1$ the two elements
are $1$ and $Q_B-T_t$.

For the rank-two calculation in Section~\ref{sec:group} we record
the dihedral multiplication formulas
\cite[Lemma~7.5 and Proposition~7.6, revised version]{Lusztig}.
Take $b=3a$, put $v=X^a$, and denote the two dagger generators by
$U=v-T_{s_1}$ and $V=v^3-T_t$. Write
\[
 \delta_v=v+v^{-1},\qquad \epsilon_v=v^3+v^{-3},\qquad
 \xi_v=v^2+v^{-2},\qquad Z=VUV-\xi_v V .
\]
Then $U^2=\delta_vU$, $V^2=\epsilon_vV$, and the original
dagger basis consists of
\[
 1,\quad U,\quad U^iVU^j\ (0\le i,j\le1),\quad Z,\quad UZ=ZU .
\]
In particular $Z=(C_{ts_1t})^\dagger$, the image under $\dagger$
of the product identity in \cite[Example~10.1]{ZhangOrder},
and $UZ$ is indexed by the longest element.
In the asymptotic bitableau labelling the one-dimensional
layers of $1,U,Z,UZ$ have shapes
$((2),\varnothing),((1,1),\varnothing),
(\varnothing,(2)),(\varnothing,(1,1))$, respectively.
Indeed the generic values of $(U,V)$ are respectively
$(0,0),(\delta_v,0),(0,\epsilon_v),(\delta_v,\epsilon_v)$.
The four middle elements have the remaining shape
$((1),(1))$. Multiplication by $U$ on the left carries
$VU^j$ to $UVU^j$, and multiplication by $U$ on the right
carries $U^iV$ to $U^iVU$. Thus the two bitableau indices can
be numbered by $i,j$, respectively, and inversion interchanges
them.

For intermediate chambers the labelled domino theorem, the
positive-parameter properties of Lusztig and the local comparison
used in \cite{ZhangSemicont} come from \cite[Theorem~1 and \S4]{TangP}
and \cite[Theorem~1.1]{TangDomino}.
The statements used there are recorded in
\cite[\S\S2.6--2.7, (H1), (H3), (L1) and (L2)]{ZhangSemicont}.
We will also use the following order criterion
\cite[Lemma~6.5]{ZhangSemicont}. Give a box $(i,j,p)$ the
rational content $c_\alpha(i,j,p)=j-i+\alpha\mathbf1_{p=1}$.
A bijection between the boxes of two bipartitions under which
these contents weakly increase implies dominance of their inverse
quotient shapes. The parameter may be replaced by any rational
number in $(r,r+1)$ because component offsets differ by an integer
only at the endpoints.

When $b>(n-1)a$, the classical asymptotic classification and character labelling
\cite{BI,BonnafeAsym}, together with \cite[Corollary~6.4]{GeckRelative}, give the original
cellular basis and its generic labels. Compare \cite[Remarks~3.2, 3.7 and \S4.6]{BJ} for the
transpose convention and the order, and \cite[Theorem~6.9]{ZhangSemicont} for the translation
to the exact dagger datum.
In particular all domino ranks $r\ge n-1$ give the same
asymptotic order and bitableau labels
\cite[Remarks~3.2 and~3.7]{BJ}. This includes integral
weights with $b=ja$ for $j\ge n$. The weights excluded in
\cite[\S4.2]{BJ} are precisely $b=ja$ with $1\le j<n$.
For comparison with Specht lattices in the asymptotic case see
\cite[Theorem~3.6]{GIP}. In type $A$, Geck identifies
the dominance ideals in the two bases of Kazhdan--Lusztig and
Murphy and describes the change of basis
\cite[Theorem~4.10 and Corollary~4.11, arXiv v2]{GeckMurphy}.

Fix the following deformation of the
universal datum. The word \emph{unramified} means that our change
of uniformizer has order one.
\[
 R=\CC[[t]],\quad q=\zeta(1+t),\quad
 \rho=\zeta^m(1+t)^\theta,\qquad q_B^2=q,\quad -Q_B^2=\rho.
 \tag{2.3}\label{eq:radial}
\]
Choose the square roots with the prescribed constant terms. The Hecke algebra has the
cyclotomic presentation
\[
 g_i=q_BT_{s_i},\quad Y_1=-Q_BT_t,\quad
 Y_{j+1}=q^{-1}g_jY_jg_j
\]
with quadratic roots $(q,-1)$ and cyclotomic roots $(\rho,1)$. The first component has root
$\rho$ in the generic representation labelling. Write $S_R(\lambda)$ for the specialized
original cellular module, $S(\lambda)=S_R(\lambda)/tS_R(\lambda)$, and $D(\mu)$ for the
quotient by the radical of its cellular form when it is nonzero. These quotients are simple
and give all simple modules by cellular theory \cite[Theorem~3.4]{GL}. Use
$d^s_{\lambda\mu}(z)$ for the coefficient of the standard vector indexed by $\lambda$ in the
Uglov canonical vector indexed by $\mu$ in the highest-weight component of the level-two Fock
space with charge $s$. Its normalization is that of \cite{BJ,Uglov}.

For a group-ring specialization the same notation denotes the images of the parameters. In the
affine Hecke presentation we use the notation $X_j$ for the corresponding commuting
Jucys--Murphy elements. By Ariki--Koike seminormal theory \cite{AK,GeckJacon}, when $q$ is not
a root of unity and $\rho$ is not an integral power of $q$, the generic cyclotomic algebra is
split semisimple. Its simples are indexed by bipartitions. In the seminormal basis indexed by
standard bitableaux, $Y_j$ has eigenvalue $\rho q^{b'-a'}$ or $q^{b'-a'}$ as the entry $j$ is
in box $(a',b')$ of the first or second component. The joint eigenvalue sequences distinguish
the tableaux, and the sum of the corresponding joint spectral idempotents of a fixed shape is
the central idempotent of that simple block.
The interpolation formula for these idempotents is that of
\cite[Example~2.16, Definition~3.1, Remark~3.2 and Theorem~3.16]{MathasSeminormal}.
In the usual cyclotomic tableau basis the projector onto a joint
eigenline is the product of the one-variable Lagrange projectors
for the $Y_j$. Its shape sum acts as the identity on the simple
of that shape and as zero on every other generic simple.
For use over other coefficient rings, recall that the
cyclotomic algebra is free over the parameter ring with
basis $Y_1^{a_1}\cdots Y_n^{a_n}g_w$,
$0\le a_i<2$, $w\in\mathfrak S_n$, where $g_w$ is a
product of the $g_i$ along a reduced word
\cite{AK,GeckJacon}. This also identifies the algebras
after any specialization of the parameters.

\subsection{Affine highest-weight categories and cyclotomic covers}\label{subsec:affprelim}
For an affine weight the level is its value on the central
element. We use the level of the shifted weight in the dot action.
For $N\ge 2$ and the affine root system of type $A_{N-1}^{(1)}$ let $W_{\rm aff}=\mathfrak
S_N\ltimes Q$ with $Q=\{(a_i)\in\ZZ^N:\sum_i a_i=0\}$, and denote its simple reflections by
$s_0,\ldots,s_{N-1}$. We distinguish this affine group from $W(B_n)$. For a composition
$\nu=(\nu_1,\nu_2)$ of $N$, let $J$ consist of all finite simple nodes except $\nu_1$. Its
finite Weyl group is $W_J=\mathfrak S_{\nu_1}\times\mathfrak S_{\nu_2}$. Let
$\widehat{\mathfrak{sl}}_N$ denote the untwisted affine algebra with its central element and
degree derivation $\partial$. Let $\omega_i$ be its fundamental weights normalized by
$\omega_i(\partial)=0$, let $\delta$ be its null root, and let
$\widehat\rho=\sum_{i=0}^{N-1}\omega_i$. Use the dot action
$w\cdot\xi=w(\xi+\widehat\rho)-\widehat\rho$ on affine weights, and call $\xi+\widehat\rho$
antidominant if its pairings with all positive real coroots are nonpositive. For the orbit
labelling take $\xi+\widehat\rho$ integral and antidominant of negative level. Its stabilizer
$W_I$ is a finite standard parabolic. Call a weight $J$-dominant when it has nonnegative
integral
pairings with the simple coroots in $J$. The $J$-dominant
weights in the dot orbit of $\xi$ are labelled by
\[
 X^J_I=\{x\in W_{\rm aff}:x\text{ longest in }W_Jx,\
                  x\text{ shortest in }xW_I\}.
\]
These double cosets have trivial intersection of the conjugate
stabilizer with the Levi. Indeed $x^{-1}$ sends positive Levi roots to negative roots, whereas
$x$ sends positive roots of $W_I$ to positive roots. Hence no positive root of $xW_Ix^{-1}$
can be a Levi root. Conversely each regular double coset (one with this trivial intersection)
has exactly one representative with these length properties. This description is that used in
\cite[Section 4.5]{Shan} and \cite[Section 3]{Gruber}. Ordinary and parabolic Verma modules
with highest weight $\xi$ are induced from the rank-one Borel highest-weight module and from
the finite-dimensional highest-weight representation of the Levi, respectively. Denote these
modules by $M(\xi)$ and $M^J(\xi)$.
In the orbit of $\xi$ abbreviate $M^J(x\cdot\xi)$ to $M_x^J$
and write $L_x$ for its simple head. Their costandards $DM(\xi)$ and $DM^J(\xi)$ are their
restricted contragredient duals (duals of individual finite free weight spaces). We always
normalize the standard--costandard map by the identity on the highest line.

We use the affine polynomial subcategory $\Aa_R^{\nu,\kappa}$ of \cite[Sections 4--5]{RSVV},
with block deformation $\tau=(\tau_1,\tau_2)$, shifted level $\kappa$ (actual central level
$\kappa-N$), and cyclotomic charge parameters $s_A=\nu+\tau$. Its finite degree-$n$
subcategory is denoted $\Aa_R$. Its standard $\Delta_{\Aa,R}(\gamma)$, for a bipartition
$\gamma$ of size $n$ with $\ell(\gamma^{(p)})\leq\nu_p$, is the ambient parabolic Verma with
shifted finite weight vector
\[
 \beta_{p,i}(\gamma)=\gamma_i^{(p)}+\nu_p+1-i+\tau_p,
 \qquad 1\leq i\leq\nu_p,
\]
concatenated in increasing $p$. See \cite[(4.1), Section 5.2]{RSVV}. The polynomial residue
labels form a lower ideal of the ambient highest-weight category by \cite[Lemma 5.15]{RSVV}.
Restricting to the specified size preserves closure under standard composition factors because
every affine root has finite part of trace zero, so the trace of the finite highest weight
(and hence the size at fixed $\nu$ and $\tau$) is constant on the weights of a standard and
its simple constituents. Here a Serre subcategory is a full subcategory closed under
subobjects, quotients and extensions. In particular the subobject lattice, the composition
multiplicities and the radical filtration of an object in a Serre subcategory are unchanged.
The finite subcategory over a local deformation ring is a split highest-weight category with
these standards, and the linkage order or the BGG order (the order generated by standard
composition-factor relations) can be used \cite[Remark~5.9 and \S5.5]{RSVV}.

A filtration by standards is a finite filtration whose successive
quotients are standard modules. We call an object with such a
filtration standard-filtered, and use the dual convention for
costandards. A projective generator is a projective object whose
finite sums surject onto all objects under consideration.
The relevant algebra is its opposite endomorphism algebra.
For the cover we use the numbering of \cite[arXiv v2]{RSVV}.
Over an analytic local deformation ring of dimension at most two,
the adding-box functor $f$ acts on standard-filtered objects.
Its iterates carry commuting Jucys--Murphy operators. For branching
and the eigenvalues on the standard sections see
\cite[Lemma~5.12]{RSVV}. The iterated vacuum object
$T_{R,n}=f^n\Delta_{\Aa,R}(\varnothing)$ commutes with residue
specialization and is tilting, meaning that it has both a standard
and a costandard filtration \cite[Lemma~5.16]{RSVV}. It is projective
when every $\nu_p\geq n$ \cite[Remark~5.40]{RSVV}. The cyclotomic
action of \cite[Proposition~8.15]{RSVV} gives
\[
 H_{s_A,R}\longrightarrow \End_{\Aa_R}(T_{R,n})^{\rm op},
 \qquad
 q_A=\exp(-2\pi\mathrm{i}/\kappa),\quad
 Q_{A,p}=\exp(-2\pi\mathrm{i}(s_A)_p/\kappa).
\]
The action is compatible with residue specialization by \cite[Propositions~8.13--8.14]{RSVV}.
When all $\nu_p\ge n$, the residue homomorphism is an isomorphism
\cite[Corollary~5.38]{RSVV}. Hom out of projectives commutes with
specialization by \cite[Proposition~2.4(b)]{RSVV}. We use the generic
linkage and separated-eigenvalue criteria of
\cite[Proposition~5.22]{RSVV}. If no non-Levi real root is integral for the deformed shifted
weights, the parabolic linkage classes in the generic fibre are singletons. The eigenvalue
sequences in the iterated adding-box functor determine the generic cyclotomic labels. We
verify these conditions on the chosen ray in Section~\ref{sec:labels}.

On bipartitions and charges, with $\mathrm{tr}$ denoting transposition, put
\[
 \gamma^\star=((\gamma^{(2)})^{\rm tr},(\gamma^{(1)})^{\rm tr}),\qquad
 s_A^\star=(-(s_A)_2,-(s_A)_1).
\]
Assume both blocks have sizes at least $n$.
At residue shifted level $-e$, \cite[Theorem 6.9]{RSVV} gives a labelled highest-weight
equivalence $\Upsilon:\Aa_k\to\Oo_k^{s_A^\star,-e}\{n\}$, where $\Oo$ is the cyclotomic
rational Cherednik category of modules locally nilpotent for the polynomial
differential-operator subalgebra. The equivalence sends $\Delta_\Aa(\gamma)$ to
$\Delta_\Oo(\gamma^\star)$, and $\Psi_k=\Hom(T_{k,n},-)$ satisfies $\Psi_k=\IM^*\KZ\Upsilon$
up to natural isomorphism. Here $\KZ$ is the exact Knizhnik--Zamolodchikov functor \cite{GGOR}
to cyclotomic Hecke modules, and $\IM$ is the Iwahori--Matsumoto isomorphism
\[
 T_i\mapsto-q_A T_i^{-1},\qquad X_j\mapsto X_j^{-1},
\]
between the parameter sets $s_A$ and $s_A^\star$. We use this equivalence only at the residue
field. The proof of \cite[Lemma~6.4]{RSVV} gives the following
composition-factor criterion. For integral charge $s$ and $\kappa=-e$, if
$[\Delta_\Oo(\lambda):L_\Oo(\mu)]\ne0$, there is a bijection between the boxes of $\lambda$
and $\mu$ with matched pairs $A,B$ satisfying
\[
 c_s(A)-c_s(B)\in e\ZZ,\qquad
 p(A)-p(B)-2(c_s(A)-c_s(B))/e\geq0,
\]
where $c_s(i,j,p)=j-i+s_p$ and $p(A)$ denotes the component. The criterion and the equivalence
also fix the direction of the highest-weight order.

For the affine $\mathfrak{gl}_N$ realization, let $\epsilon_1,\ldots,\epsilon_N$ be the
coordinate weights, $\det=\sum_i\epsilon_i$ and $\operatorname{pr}$ the projection to the
trace-zero subspace. In \cite[Section~5.2.2]{RSVV} the finite vector used for the shift is
$\rho_{\rm gl}=(0,-1,\ldots,1-N)$, whose trace-zero projection is the usual finite half-sum
$\rho_{\rm sl}$. The highest energy coordinate of a standard of finite highest weight
$\lambda$ is $-\langle\lambda,2\rho_{\rm gl}+\lambda\rangle/(2\kappa)$ in that convention.
Write $X^{(j)}$ for a loop mode of a matrix $X$. The contragredient operations of
\cite[Section~5.3.2]{RSVV} and \cite[Section~2.3]{Shan} send it to $(-1)^j(X^{\mathsf
T})^{(-j)}$ and $(X^{\mathsf T})^{(-j)}$, respectively. For the trace factor put $I$ equal to
the identity matrix and write $a_j=I^{(j)}$, $b_j=I^{(-j)}$ for $j>0$. The trace and
trace-zero loop factors commute, and the trace contribution to the Sugawara energy operator
$\mathcal L_0$ is read from \cite[Section~5.2.1]{RSVV}. The relation $[\mathcal L_0,b_j]=j
b_j$ will be used to identify the scalar commutators and compare the pairings.

\subsection{Parabolic KL and Fock-space polynomials}\label{subsec:klprelim}
Write $x\leq y$ for Bruhat order, the subword order on the affine Coxeter group. Use
$(H_s+z)(H_s-z^{-1})=0$ for the ordinary affine Hecke algebra, with canonical basis
$\underline H_y=\sum_x h_{x,y}(z)H_x$, $h_{y,y}=1$ and $h_{x,y}\in z\ZZ[z]$ for $x<y$. Thus
$h_{x,y}(z)=z^{\ell(y)-\ell(x)}P_{x,y}(z^{-2})$, with $P_{x,y}$ the ordinary KL polynomial.
Define the signed inverse coefficients by
\[
 H_x=\sum_y(-1)^{\ell(x)+\ell(y)}Q_{x,y}^{\rm inv}(z)\underline H_y .
\]
For a finite parabolic $W_I$, the induced right antispherical module is
$\operatorname{sgn}_I\otimes_{\mathcal H_I}\mathcal H$ with the character $H_s\mapsto-z$.
Write $N_r$ for the
image of $H_r$ in this module for $r$ shortest in $W_Ir$, and
$\underline N_s=\sum_r n^I_{r,s}N_r$ for its canonical basis.
Denote the direct antispherical canonical coefficients by $n^I_{r,s}(z)$, indexed by shortest
left coset representatives. For $W_J$ the spherical module uses $H_s\mapsto z^{-1}$, with
standard and canonical bases $M_u,\underline M_u$. Its signed inverse coefficients $m_J^{u,v}$
are defined by
\[
 M_u=\sum_v(-1)^{\ell(u)+\ell(v)}m_J^{u,v}(z)\underline M_v .
\]
The projection sends $H_{ar}$ to $(-z)^{\ell(a)}N_r$
for $a\in W_I$, and $\underline H_s$ to $\underline N_s$ for
shortest $s$. The spherical embedding sends $M_v$ to
$\underline H_{w_J}H_v$ and $\underline M_v$ to
$\underline H_{w_Jv}$, where $w_J$ is the longest element of
$W_J$. See \cite[Appendix~A, pp.~11--12 of arXiv v2]{Gruber}
and the proof of \cite[Proposition~3.4]{Soergel}.

A standard Koszul algebra is a positively graded algebra with semisimple degree-zero part and
linear resolutions of its standard modules (and the dual condition for costandards). In
particular it is Koszul, generated in degrees zero and one. Finite negative-level parabolic
truncations admit such a grading,
with simples and the heads of standards in degree zero
\cite[Theorem~3.12 and Theorem~6.4, arXiv v2]{SVV}.
See also \cite[proof of Theorem~3.3]{Gruber}. The grading filtration of a standard generated
by its head agrees with the radical filtration, by the argument in
\cite[proof of Proposition~2.4.1]{BGS}. Let
\[
 D_{x,y}(z)=\sum_{i\geq0}
 [\widehat\Delta_x:\widehat L_y\langle i\rangle]z^i,\qquad
 P_{x,y}^{\rm Ext}(z)=
 \sum_{i\geq0}\dim\operatorname{Ext}^i(L_y,\nabla_x)z^i,
\]
where hats denote the graded lifts and $\langle i\rangle$ the shift putting a degree-zero
simple in degree $i$. Gruber's formulas \cite[Theorem~3.3 and its proof]{Gruber} give
\begin{equation*}\tag{2.4}\label{eq:gruber}
 D_{x,y}=m_J^{w_Jx,w_Jy},\qquad
 P_{x,y}^{\rm Ext}=n^I_{x^{-1},y^{-1}},\qquad
 P^{\rm Ext}(-z)^{\mathsf T}D(z)=1.
\end{equation*}
The formulas are for the appropriate finite lower Bruhat truncations and the negative-level
representatives above. No inverse of an infinite matrix is implicit.

Finally, for an integer charge $s$, the level-two Fock space for the quantum affine algebra
$U_z(\widehat{\mathfrak{sl}}_e)$ is spanned by vectors $|\lambda,s\rangle$ labelled by
bipartitions. An addable (respectively removable) node is a box whose addition
(respectively removal) leaves a multipartition. Write $|\varnothing,s\rangle$ for the vacuum vector indexed
by the empty bipartition $(\varnothing,\varnothing)$.
A node $(i,j,p)$ has residue $c_s(i,j,p)$ modulo $e$. The Chevalley generator $f_a$ adds nodes
of residue $a$ with coefficient $z^{N_a^>}$, where $N_a^>$ counts the greater addable minus
removable nodes in the charge order \cite{Uglov,Jacon}. In the BJ order, content increases and
ties are ordered by decreasing component; Uglov's original order has increasing component on
ties. In the node-count formula the greater nodes are counted relative to the node being
added. The vacuum submodule is generated by $|\varnothing,s\rangle$. Its canonical vectors are
bar invariant, congruent to their leading standard vector modulo $z$ times the polynomial
lattice, and triangular. The bar is semilinear for $z\mapsto z^{-1}$ and commutes with the
Chevalley generators on that submodule \cite[Proposition~4.12]{Uglov}. Denote by $\Bip_e^s(n)$
its canonical labels, and by $d^s_{\lambda\mu}(z)$ the standard coefficient in the canonical
vector with label $\mu$ in the BJ convention. For use in the examples, put
$[j]_z=(z^j-z^{-j})/(z-z^{-1})$, $[j]_z!=\prod_{i=1}^j[i]_z$ and $f_a^{(j)}=f_a^j/[j]_z!$, the
divided powers. The bar commutes with these operators. In original Uglov notation set
\[
 G^\pm_U(\gamma,s)=\sum_\delta
   \Delta^{\pm,U}_{\gamma,\delta}(s;z)|\delta,s\rangle.
\]
The canonical-vector label is the first index. The minus vector is normalized modulo $z^{-1}$
in the lattice over $\ZZ[z^{-1}]$. For finite wedges the same canonical bases and coefficients
are defined by the bar and the corresponding triangular conditions. In
\cite[Remark~3.27(i)]{Uglov} the finite negative coefficients
are parabolic sums of negative KL polynomials. Their stabilization
to the semi-infinite wedge is given in
\cite[\S4.4, Lemma~4.10, (40) and the paragraph following Proposition~4.11]{Uglov}.
The inversion formula \cite[Theorem~5.15]{Uglov} reads
\[
 \sum_\delta
 \Delta^{-,U}_{\gamma^\star,\delta^\star}(s^\star;z^{-1})
 \Delta^{+,U}_{\mu,\delta}(s;z)=\delta_{\gamma,\mu}.
\]
All these are polynomial identities. We will give the bead and group dictionary needed to use
them in Section~\ref{sec:graded}.

We also use the ungraded result of Ariki \cite{Ariki} in the conventions of
\cite[Section~2.3]{BJ}. The simple Hecke modules are indexed by $\Bip_e^s(n)$ so that the
coefficient $d^s_{\lambda\mu}(1)$ is the generic-to-residue decomposition number. The
canonical columns with these labels are unitriangular for $\unlhd_r$ when $m\leq r<m+e$, as in
the proof of \cite[Theorem 4.5]{BJ}. Together with the cellular order and (B$'$), this
identifies the surviving cellular labels. The argument will be recalled in
Section~\ref{sec:mainproof}.
For the derivative identity, a polynomial
$\sum_i c_i z^i$ encoding layer multiplicities has derivative
$\sum_i i c_i$ at $1$. Each layer $i$ is counted in exactly $i$
positive filtration terms. This is the test in \cite[\S9]{LLT}.
For cyclotomic variants see \cite[Corollary~2.7 and Theorem~2.8]{Yvonne}
and \cite[Lemma~4.1 and Theorem~4.14]{Mathas}.

The graded comparison is treated in
\cite[Theorem~5.23 and Corollary~5.24, published version]{Webster}.
In Section~\ref{sec:graded} we give the conversion to the charge
order, transpositions and variable of \cite{BJ}.

We recall the index conventions in Uglov's finite-wedge comparison \cite[Section~3]{Uglov}.
The extended affine group $\widehat W=\mathfrak S_N\ltimes\ZZ^N$ acts on the right on integer
tuples, with translations adding $e$ times their translation vectors. Each integer in a
strictly decreasing wedge index $\mathbf k$ is written uniquely as $c+e(d-1)+2eb'$ with $1\leq
c\leq e$, $1\leq d\leq2$, $b'\in\ZZ$. Its residue vector $a(\mathbf k)$ is the nondecreasing
rearrangement of the $c$-coordinates. The block vector is the decreasing rearrangement of the
$d$-coordinates. Order the entries first by decreasing $d$ and then by decreasing $c+eb'$ to
form the tuple $\zeta(\mathbf k)$ of Proposition~3.20 of \cite{Uglov}. Write $W_a$ for the
stabilizer of $a=a(\mathbf k)$, and $r_{\mathbf k}$ for the shortest left $W_a$ representative
with $a\cdot r_{\mathbf k}=\zeta(\mathbf k)$. For a pair of wedges with the same residue and
block vectors, Uglov's Remark~3.27(i) gives
\[
 \Delta^{-,U}_{\mathbf k,\mathbf l}(q_U)=
 \sum_{b\in W_a}q_U^{-\ell(b)}\mathcal P^-_{b r_{\mathbf l},r_{\mathbf k}}(q_U).
\]
Here $q_U$ is Uglov's Hecke variable and the negative KL coefficient is
$(-q_U)^{\ell(x)-\ell(y)}P_{x,y}(q_U^2)$ for $x\leq y$ (zero otherwise), in the normalization
of \cite[Section~3.2]{Uglov}. The wedge coefficients vanish across different sectors. For the
affine dictionary with two blocks we follow the
ordered wedge convention in \cite[Appendix~A.4.2, (A.7), arXiv v2]{VV}. The
finite-to-semi-infinite stabilization quoted above uses the ordinary wedge partition degree.
Given a charged infinite decreasing wedge, subtract the vacuum sequence
$s_{\mathrm{tot}},s_{\mathrm{tot}}-1,\ldots$ coordinatewise, where $s_{\mathrm{tot}}$ is the
sum of the charges. This gives the ordinary partition of the wedge.

\begin{definition}
The normalized radial Bonnaf\'e--Jacon statement in this paper is the equality
\[
 \sum_{i\geq0}
 [J^iS(\lambda)/J^{i+1}S(\lambda):D(\mu)]z^i
 =d^s_{\lambda\mu}(z) \qquad(D(\mu)\ne0).
 \tag{2.5}\label{eq:target}
\]
It is formulated for the universal cellular datum just described. The proof only uses its two
properties (B) and (B$'$).
\end{definition}
In \cite[\S4.5, Conjecture~C]{BJ}, $m=d+pe$ for the
chosen representative $d$ of the residue and the integer $p$
occurring there. Equation~\eqref{eq:target} includes the
degree-zero term. Our radial homomorphism into $\CC[[t]]$ may
have a kernel. To get a valuation of the universal
fraction field one needs an injective map. We construct one in
Section~\ref{subsec:valuation}.

\begin{example}[Why the normalization matters]
In rank one the original dagger basis element $c=Q_B-T_t$ satisfies
\[
 c^2=(Q_B+Q_B^{-1})c=\frac{1-\rho}{Q_B}c.
\]
When $\rho(0)=1$, its rank-one Gram form has valuation one along \eqref{eq:radial}. After the
ramified substitution $t\mapsto t^h$ its valuation is $h$. Thus a ramified substitution can
change the filtration polynomial. For
an example with the same center and value group $\ZZ$ one must
also impose injectivity and normalize the value group. We address
both conditions in Section~\ref{subsec:valuation}.
\end{example}

\subsection{Geometric localization and weights}\label{subsec:geomprelim}
We use right $\mathcal D$-modules with the conventions of \cite[Sections 3--6, Appendices
A--B]{Shan}, based on negative-level affine localization \cite{KT}. Let $G$ denote the affine
Kac--Moody group, $B$ its Borel subgroup, $N_+$ the unipotent radical of $B$, $T=B/N_+$, and
$Q_J$ the standard parabolic with Levi $J$. The flag ind-scheme $X=G/B$ has the enhanced
$T$-torsor $X^\dagger=G/N_+$. For a subset $Z$ of $X$, $Z^\dagger$ denotes its preimage. Write
$X_v=B\dot v B/B$ for an ordinary cell, and $Y_x=Q_J\dot x B/B$ for a parabolic cell indexed
by a longest left representative. The ordinary cell $X_x$ is open dense in $Y_x$. Its
dimension, also the dimension of $Y_x$, is $\ell(x)$. Their closures are finite-dimensional
Schubert varieties. All holonomic objects are taken with finite Schubert support in the
admissible-torsor construction of \cite[Sections 3.4, 4.5 and Appendix A]{Shan}. For the
locally closed affine immersions in use, the shriek and star extension functors are exact in
the holonomic categories. The middle extension is the image of the natural shriek-to-star map.
The simple middle extension of an irreducible local system is its intersection cohomology (IC)
object. An integral residual twist $\xi$ defines rank-one right modules $\mathscr A_v^\xi$ and
$\mathscr B_x^\xi$ on the enhanced ordinary and parabolic cells by the canonical density
module tensored with the pullback of the twisting line. The generalized-monodromic category
permits nilpotent action of the ideal of the right infinitesimal character $-\xi$, with weak
$T$-equivariance. In the geometric discussion the symbol $\Gamma$ denotes a
functor, the equivariant global sections of \cite[(3.16)]{Shan}. The completed sections
$\widehat\Gamma$ use the smooth Kashiwara flag quotients, and $\overline\Gamma$ denotes their
Cartan-locally-finite submodule. There is an inclusion $\Gamma\hookrightarrow\widehat\Gamma$
for these objects (Appendix A.3).
Here is the chart notation used below. As in
\cite[Appendices A.1--A.4 and B.1]{Shan}, a sufficiently deep
negative-root quotient gives a smooth finite stage
$\mathfrak X_l^y$ and an opposite chart $V_l^y$ containing
the ordinary cell under consideration. Write $j_l^y$ for the
chart inclusion, $i_{v,l}$ for the cell inclusion and
$\mathfrak n_l^-$ for the negative-root tail factored out at
this stage. The Poincar\'e--Birkhoff--Witt (PBW) description
of the direct image gives polynomials in the normal derivatives
over the sheaf on the cell. The enveloping algebra of a Lie
algebra $\mathfrak u$ is denoted by $U(\mathfrak u)$.
The infinitesimal left action gives the differential operator
$\delta_l(p)$ attached to an enveloping algebra element $p$.
This is the local calculation of
\cite[Appendix A.4 and Lemma~B.1]{Shan}.

For a dominant integral affine weight $\eta$, let $V(\eta)$
be the integrable highest-weight representation with highest
vector $v_\eta$. Write $V_x(\eta)$ for the Demazure submodule
generated by the extremal vector $\dot x v_\eta$ under the
positive Borel. The stabilizer $W_\eta$ is generated by the
simple reflections with $\langle\eta,\alpha_j^\vee\rangle=0$.
For minimal representatives $x,y$ of the right cosets modulo
$W_\eta$, the extremal vector of weight $x\eta$ lies in
$V_y(\eta)$ exactly when $x\le y$
\cite[Proposition~3.4, arXiv v3]{BessonHong}. Together with the
one-dimensionality of extremal weight spaces, this gives the
needed vanishing criterion even when $\eta$ is singular.
Closure order for the parabolic orbits is the Bruhat order on
the corresponding cosets \cite{Kumar}. We use the identification
of left cosets with right cosets by inversion.

We use Shan's geometric results for any finite standard parabolic
subgroup, as in \cite[Remark~6.7, published version]{Shan}.
\begin{enumerate}
\item If $\xi+\widehat\rho$ is antidominant, $\Gamma$ is exact on the residual and
generalized-monodromic categories \cite[Proposition~4.1]{Shan}. On ordinary shriek and star
extensions it gives the ordinary Verma and dual Verma. The middle extension maps to the simple
if the representative is shortest on the right modulo the stabilizer, and to zero otherwise
\cite[Proposition~4.2]{Shan}. The corresponding assertions for the parabolic cell with
dominant weight hold by \cite[Proposition~4.6]{Shan}.
\item The ordinary open immersion $r:X_x^\dagger\hookrightarrow Y_x^\dagger$ is affine. The
adjunction maps $r_!r^*\mathscr B_x^\xi\to\mathscr B_x^\xi$ and $\mathscr B_x^\xi\to
r_*r^*\mathscr B_x^\xi$ are a surjection and an injection, respectively
\cite[Lemma~4.4]{Shan}. The PBW chart calculation of Appendices A.4 and B.1 identifies the
completed ordinary star sections, at each finite quotient of the opposite unipotent group,
with the corresponding truncated Poincar\'e--Birkhoff--Witt (PBW) space and its Cartan
character. We will make the modification of the character for a general relative direction
explicitly in Section~\ref{sec:geometry}.
\item For a boundary function $f$ nonvanishing on the open cell and vanishing on its boundary,
the logarithmic system at $R_h=\CC[u]/(u^h)$ is generated over $\mathcal O_{\CC^\times}\otimes
R_h$ by $x^u$ with $x\partial_x(x^u)=u x^u$. On tensoring the open module with its pullback,
write $\psi_h$ for the natural shriek-to-star morphism. The geometric cokernels of $u\psi_h$
stabilize for large $h$, and the geometric Jantzen filtration is the intersection of the
kernel of $u$ with the image of $u^i$ in the stable cokernel \cite[Section 5.5]{Shan},
\cite[Lemma 2.1]{Beilinson}. The construction is local on the finite support and depends only
on the restriction of the function to it, by \cite[Lemma 4.2.1 and Remark 4.2.2(iii)]{BB} and
\cite[Remark 5.2(c)]{Shan}.
\item For a polarizable pure Hodge module of weight $b$ with no summand supported on the zero
locus of $f$, the perverse-normalized unipotent nearby cycles $\Psi=\psi_{f,1}M$ carry the
monodromy weight filtration centered at $b-1$ \cite[Section~1.19]{SaitoIntro}. This is the
increasing filtration for the nilpotent logarithm of monodromy $N:\Psi\to\Psi(-1)$
characterized by $N W_j\subset W_{j-2}$ and the isomorphisms on opposite graded pieces about
that center. Here $(-1)$ denotes the Tate twist. The nearby- and vanishing-cycle exact
sequences identify the boundary kernel of the shriek-to-middle-extension map with $\ker N$ for
a pure middle extension. Morphisms of mixed Hodge modules are strict for weights \cite{Saito}.
The weight comparison in \cite[Corollary 5.1.3]{BB} is stated in the mixed-sheaf setting. For
complex mixed Hodge modules we use the same maximal-extension and monodromy argument, with
Saito's nearby-cycle weight theorem \cite[Sections 1.19 and 2.5]{SaitoIntro}. The argument is
recalled in Section~\ref{sec:geometry}. In the conventions of \cite[Proposition 6.1]{Shan},
the step $i$ corresponds to weight at most $\ell(x)-i$. Mixed Hodge modules carry their
increasing weight filtration and polarizable pure layers are semisimple \cite{Saito}. Smooth
pullback shifted by the relative dimension preserves purity and shifts weights by that
dimension. In the integral twist, the twisting line is trivialized on the enhanced torsor. The
weight-character computation is \cite[(6.6)]{Shan}. Writing $Q_{a,b}^{\rm inv}(z)$ for the
signed inverse ordinary KL coefficients just defined, it gives the coefficients
\[
 \sum_{a\in W_J}(-1)^{\ell(a)}
 q_{\rm H}^{(\ell(ax)-\ell(y))/2}
 Q_{ax,y}^{\rm inv}(q_{\rm H}^{-1/2})
\]
on the simple Hodge module supported on $\overline Y_y$. Here $q_{\rm H}$ is the formal
Tate-weight variable, independent of the Hecke parameter in \eqref{eq:radial}. The simple has
weight $\ell(y)$. The general parabolic version follows by the ordinary-cell alternating sum
in \cite[Remark~6.3 and Lemma~6.2]{Shan}, with $W_J$ in place of the full finite Weyl group.
\end{enumerate}
To apply the geometric weight formula to our algebraic deformation,
we prove a finite-level comparison in Section~\ref{sec:geometry}
using the localization argument of \cite[Proposition~5.4 and Appendix~B]{Shan}.
The stabilization step uses the identification of the kernel in
\cite[proof of Proposition~5.5, (5.8)]{Shan}. The comparison in finite type with singular
characters is \cite[Theorem~5.7, arXiv v1]{Xiao}. Here the shifted affine
level is negative. The weights are independent of the trivialization of the highest line. The
algebraic comparison requires the
normalization by a unit in \eqref{eq:J}.

\subsection{Valuations, initial forms and residue fields}\label{subsec:dvr}

We spell out two conventions for \cite[\S4.5, p.~16 of arXiv v3]{BJ}.
The defining display for the $i$th lattice prints $\mathfrak p^m$.
We read this as $\mathfrak p^i$, in keeping with the filtration
index, the description of the first two terms there and \eqref{eq:J}.
At a compatible valuation ring we first reduce over its residue
field and then extend scalars to $k$. We include the embedding
of the residue field into $k$ in the definition of compatibility.

\roomfor{11}
\begin{example}[The center and the residue field]\label{ex:residue}
Take $A_0=\ZZ[q_B^{\pm1},Q_B^{\pm1}]$, $k=\QQ(\mathrm i)$
and $q_0=Q_0=\mathrm i$ with $\mathrm i^2=-1$.
For an indeterminate $L$, put
\[
 q_B=\mathrm i(1+t),\qquad Q_B=\mathrm i(1+Lt)
       \quad\text{in } k(L)((t)).
\]
These two elements generate $k(L,t)$ over $k$, so the assignment
embeds $K_0$. The restricted valuation has value group $\ZZ$
since $q_B^2+1$ has order one. Its center on $A_0$ is the
prescribed kernel. Yet $(Q_B^2+1)/(q_B^2+1)$ has residue $L$.
The residue field therefore admits no embedding into $k$.
\end{example}

For a field $F$, let $B=F[[x,y]]$, with maximal ideal
$\mathfrak m=(x,y)$. The order of a nonzero series is the least
total degree of any nonzero term. The order of zero is $+\infty$.
For a series of order at least $b$, we use its homogeneous
component of degree $b$. When the order equals $b$, this
component is its initial form. An arc through the
origin is a substitution $x=x(t),\,y=y(t)$ in $tF[[t]]$.
If $x(t)=ct^h+O(t^{h+1})$ and
$y(t)=c\theta t^h+O(t^{h+1})$, with $c\ne0$ and $h\ge1$, we
call $[1:\theta]$ its direction and $h$ its order. Here
$O(t^a)$ denotes an element of $t^aF[[t]]$.

For a square matrix $G$ of size $N$ let $I_j(G)$ be the ideal
generated by its $j$-rowed minors, with $I_0(G)=(1)$.
For a finitely generated ideal, its order is the minimum
of the orders of its generators. In exterior bases the
entries of $\bigwedge^j G$ are these minors. The ideal is the
$(N-j)$th Fitting ideal of $\operatorname{coker}G$ and commutes
with base change \cite[Tag 07Z6]{Stacks}.
Over a DVR, if the elementary exponents are
$a_1\le\cdots\le a_N$, Smith form gives
$\ord_u I_j(G)=a_1+\cdots+a_j$.
In the source of the matrix, the reductions of the Smith vectors
with exponent at least $i$ span $J^i$. We view a Gram matrix as
the map from the left lattice to the dual of the right lattice.

We use three facts about the coefficient rings. A finitely
generated torsion-free abelian group is free. If it has rank $d_0$,
then $\QQ[\Gamma]$ is a Laurent polynomial ring of dimension $d_0$.
Since $P$ in the introduction meets $\ZZ$ only in zero, localizing
at nonzero integers preserves its height. The residue field of
$A_P$ is $F=\QQ(\chi(\Gamma))$. The dimension formula and the
criterion for a one-dimensional normal local ring give
\begin{equation*}\tag{2.6}\label{eq:height}
 \operatorname{ht}P=d_0-\operatorname{trdeg}_{\QQ}F,\qquad
 \operatorname{ht}P=1\ \Longrightarrow\ A_P\text{ is a DVR}
\end{equation*}
\cite[Tags 07NB and 00PD]{Stacks}.
Indeed $A$ is Noetherian and normal. The field $F$ embeds in
$\CC$ by choosing algebraically independent images of a finite
transcendence basis and extending the embedding algebraically.

Finally, the cellular semisimplicity criterion
\cite[\S3, Theorems~3.4 and~3.8]{GL} says that over a field a
cellular algebra is semisimple precisely when all its cellular
forms are nondegenerate. Its simple modules are absolutely simple.
We also use the stability of the ordering of nodes at separated
charges \cite[\S2.5]{Fayers}. At charge $(m,0)$, if $m>|\lambda|$
then the contents of all addable and removable nodes of component
one of $\lambda$ exceed those of component two. For fixed residues
this makes the lowering operators independent of further increases
of $m$ by multiples of $e$ in these degrees. For stabilization
on the full higher-level Fock space see \cite[Theorem~5.2]{YvonneStable}.

\section{The saturated-corner theorem}\label{sec:transfer}
\begin{lemma}[Tensor lattice rigidity]\label{lem:tensor}
Let $L,L',M,M'$ be finite free modules of positive rank over $R$. Suppose $f:L_K\to L'_K$ and
$g:M_K\to M'_K$ are isomorphisms and $f\otimes g$ restricts to an isomorphism of the tensor
lattices. Then there is an integer $c$ such that $u^{-c}f$ and $u^cg$ restrict to isomorphisms
of the respective lattices.
\end{lemma}
\begin{proof}
Apply Smith normal form to the two maps after clearing denominators, then restore the
resulting shifts of the exponents. If their elementary exponents are $a_i,b_j$, the tensor map
has elementary exponents $a_i+b_j$. An integral lattice isomorphism has all elementary
exponents zero. Consequently $a_i=c$ and $b_j=-c$ for every $i,j$.
\end{proof}

\begin{example}
Let $L=L'=R^2$ and $M=M'=R^2$. The maps $f=u^3\operatorname{id}$ and
$g=u^{-3}\operatorname{id}$ have integral tensor product although neither is an integral
isomorphism. Lemma~\ref{lem:tensor} shows that this opposite uniform scaling is the only
possible defect. The tensor product
$\operatorname{diag}(u,1)\otimes\operatorname{diag}(u^{-1},1)$ has elementary exponents
$-1,0,0,1$ and is not an integral isomorphism.
\end{example}

For the cyclotomic Schur functor, compatibility with the Jantzen
filtration and the equality of layer multiplicities for surviving
labels are proved in \cite[Lemma~3.3 and Proposition~3.4]{WadaJantzen}.
For the comparison of cell modules and forms with KZ images in
the Coxeter setting under the hypotheses there, see \cite[\S4.6]{CGG}.
Our hypotheses specify the order and the generic blocks of an
arbitrary cellular corner. We must recover the two integral
lattices and their multiplication pairing from these data.
\begin{theorem}[Saturated-corner transfer]\label{thm:transfer}
Let $A_R$ be a finite free split highest-weight algebra with split semisimple generic fibre,
and let $H_R=\varepsilon A_R\varepsilon$ for an idempotent $\varepsilon$. Suppose $H_R$ has a
cellular datum satisfying both conditions below.
\begin{enumerate}
\item Every generic standard has nonzero corner, and the resulting generic simple modules
correspond bijectively to the generic cellular modules, with their specified labels.
\item There is a single ordering $\lambda_1,\ldots,\lambda_N$ giving both a cellular
lower-ideal filtration $(I_j)$ of $H_R$ and a split heredity filtration $(H_j)$ of $A_R$,
removing highest-weight maximal labels first.
\end{enumerate}
For every label there are integral isomorphisms of left and right $H_R$-modules, respectively,
\[
 f:S_R(\lambda)\xrightarrow{\sim}\varepsilon\Delta_R(\lambda),
 \qquad
 g:S_R^{\rm r}(\lambda)\xrightarrow{\sim}
       (\varepsilon\nabla_R(\lambda))^\vee ,
\]
where $(-)^\vee=\operatorname{Hom}_R(-,R)$ and $S_R^{\rm r}(\lambda)$ denotes the right cell
lattice. They identify the original cellular pairing with the restriction of the split
heredity-layer pairing. In particular $f$ induces, for all $i\geq0$, an isomorphism
\[
 J^iS_k(\lambda)\simeq \varepsilon J^i\Delta_k(\lambda).
 \tag{3.1}\label{eq:transfer}
\]
The cellular simple $D(\mu)$ is the image of $L(\mu)$ under the corner functor when that image
is nonzero, and the cellular Jantzen multiplicities are the standard Jantzen multiplicities
with the killed simple labels omitted.
\end{theorem}
\begin{proof}
For this use of saturation, see \cite[Proposition~6.5]{GGOR}
and the proof of the theorem in \cite[\S4.4]{CGG}.
The equality of the specified generic blocks gives
\[
 K I_j=\varepsilon(K H_j)\varepsilon.
\]
The modules $I_j$ and $\varepsilon H_j\varepsilon$ are saturated in $H_R$. For the former this
follows from its cellular basis. For the latter its quotient is the corner of $A_R/H_j$, a
direct summand of a free $R$-module. For a saturated submodule $U$ of a free module $V$, one
has $U=V\cap KU$ inside $KV$. Hence $I_j=\varepsilon H_j\varepsilon$ for all $j$.

Fix a layer and put $C=A_R/H_{j-1}$. Let $p$ be the idempotent of \eqref{eq:heredity} for this
layer. Its corner is the $H_R$-bimodule
\[
 \varepsilon CpC\varepsilon\simeq
 \varepsilon Cp\otimes_R pC\varepsilon,
\]
with product determined by the pairing
\[
 pC\varepsilon\times\varepsilon Cp\longrightarrow R,\quad
 (y,x)\longmapsto yx\in pCp=Rp.
 \tag{3.2}\label{eq:pairing}
\]
By the equality of ideals the same layer is $S_R(\lambda)\otimes S_R^{\rm r}(\lambda)$. Both
tensor factors on each side are generically simple left or right modules for the same split
matrix block. By Schur's lemma the induced generic bimodule isomorphism has the form
$f_K\otimes g_K$. Indeed one first chooses any left and right isomorphisms, and the difference
from the given bimodule map is a scalar. Lemma~\ref{lem:tensor} gives integral factor
isomorphisms $f,g$ without changing their tensor product. The rescaled maps are still
intertwiners over $K$. Their integral restrictions are intertwiners over $R$, since both
target lattices are torsion-free.

Compare the products of two simple tensors under this tensor isomorphism. The equality of
products and freeness imply
\[
 \beta_\lambda(y,x)=\langle g(y),f(x)\rangle
\]
for all $x,y$, where the right-hand pairing is \eqref{eq:pairing}. To identify
\eqref{eq:pairing} with the canonical standard--costandard map, before taking the corner use
$Cp=\Delta_R(\lambda)$ and $(pC)^\vee=\nabla_R(\lambda)$. Multiplication gives their map, and
its value on the $p$-lines is one, since $p^2=p$. Thus it has the canonical unit
normalization. After taking the corner it is precisely the restriction to
$\varepsilon\Delta_R(\lambda)$ paired with the right corner. In particular no power of the
uniformizer has been introduced.

Let $\beta^\sharp(x)$ be the functional $y\mapsto\beta_\lambda(y,x)$.
Writing $\phi$ for the standard--costandard map, we obtain the commutative
square of lattices
\[
 \begin{array}{ccc}
 S_R(\lambda)&\xrightarrow{\ \beta^\sharp\ }&
                       (S_R^{\rm r}(\lambda))^\vee\\
 {\scriptstyle f}\big\downarrow &&\big\downarrow
                       {\scriptstyle (g^\vee)^{-1}}\\
 \varepsilon\Delta_R(\lambda)&
          \xrightarrow{\ \varepsilon\phi\ }&
                       \varepsilon\nabla_R(\lambda).
 \end{array}
\]
Multiplication by $\varepsilon$ is exact and commutes with reduction. The direct summand
$\varepsilon\nabla_R$ satisfies
\[
 u^i\varepsilon\nabla_R=\varepsilon\nabla_R\cap u^i\nabla_R.
\]
It follows that
\[
 (\varepsilon\phi)^{-1}(u^i\varepsilon\nabla_R)
 =\varepsilon\phi^{-1}(u^i\nabla_R).
\]
Together with the pairing identification this proves \eqref{eq:transfer}. Finally
$\Delta_k/J^1\Delta_k=L(\lambda)$ by the canonical pairing. Exactness gives the corresponding
assertion for the cell quotient. The simple-module correspondence recalled in
Section~\ref{sec:prelim} identifies the nonzero corner images
without merging labels. Taking composition factors in the exact functor now proves the
multiplicity assertion.
\end{proof}

\begin{example}[A split heredity corner with prescribed filtration degree]
Fix $h\geq1$ and let $E_{ij}$ be the $2$-by-$2$ matrix units over $K$. In the product algebra
$\operatorname{Mat}_2(K)\oplus K$ consider the $R$-span of
\[
 p=(E_{11},0),\quad q=(E_{22},1),\quad
 x=(E_{12},0),\quad y=(u^hE_{21},0),\quad c=(u^hE_{22},0).
\]
It is a unital algebra $A_R$ with identity $p+q$. Its multiplication satisfies $xy=u^hp$,
$yx=c$ and $c^2=u^hc$. The ideal $A_RpA_R$ has basis $p,x,y,c$. Multiplication identifies
$A_Rp\otimes_RpA_R$ with this ideal, and $pA_Rp=Rp$. The quotient is $R$, so the chain
$0\subset A_RpA_R\subset A_R$ is a split heredity chain. The generic algebra is
$\operatorname{Mat}_2(K)\oplus K$.

Take the corner idempotent $q$. Then $qA_Rq=Rq\oplus Rc$, with identity $q$ and relation
$c^2=u^hc$. This commutative algebra is cellular for the identity involution and two labels
$\alpha<\beta$ with basis elements $c,q$, respectively. Both generic labels survive, and the
common ideal chain is $0\subset Rc\subset qA_Rq$. The cellular forms for $\alpha,\beta$ are
the scalars $u^h,1$. On the standard associated to $p$, the corner lattices are generated by
$y$ and $x$ and the restricted pairing is exactly $xy=u^hp$.

Over $k$, the sole cellular simple is $D(\beta)$, and the two Jantzen polynomials (with their
common simple column) are
\[
\begin{array}{c|c|c}
\text{cell label}&\text{Gram scalar}&
 \sum_i[J^iS/J^{i+1}S:D(\beta)]z^i\\ \hline
\alpha&u^h&z^h\\
\beta&1&1
\end{array}
\]
In particular the corner of the head of the first standard is zero at residue although its
generic corner is nonzero. The full filtration degree is nevertheless preserved by
Theorem~\ref{thm:transfer}.
\end{example}

\begin{remark}
The corner functor preserves the filtration in
\eqref{eq:transfer}. Exactness alone gives no corresponding
identity for the radical filtration of the corner module.
\end{remark}

For comparison with the type $A$ change of basis, see
\cite[Theorem~4.10, Corollary~4.11 and Remark~5.7]{GeckMurphy}.
Here the common ideals determine the integral pairings.

\begin{corollary}[Rigidity between cellular data]\label{cor:two-cell}
Let $H_R$ be finite free over a DVR, with split semisimple generic fibre. Suppose that two
cellular data on $H_R$ have the same generic simple labels and admit a common linear ordering
of those labels giving lower-ideal filtrations for both data. Then their left cell lattices
with corresponding labels are isomorphic, by maps preserving every Jantzen filtration degree
and identifying the corresponding nonzero cellular simple quotients.
\end{corollary}
\begin{proof}
By the intersection argument of \cite[Proposition~6.5]{GGOR} and \cite[\S4.4]{CGG}, the
lower-ideal filtrations consist of saturated sublattices with identical generic ideals, so
coincide. At a single label the two layer presentations are tensor products of the respective
left and right cell lattices, with multiplication governed by their cellular pairings. The
identification of the two presentations factors over the fraction field as a tensor product of
intertwiners, by the split matrix-block argument in the proof of Theorem~\ref{thm:transfer}.
Lemma~\ref{lem:tensor} rescales the factors inversely to integral module isomorphisms without
changing their tensor product. Multiplication of tensors then identifies the two original
pairings, as in that proof. Formula~\eqref{eq:J} gives the asserted filtered isomorphism. In
particular the degree-zero quotients agree.
\end{proof}

For the grading assertion compare the proof of
\cite[Proposition~2.4.1]{BGS}. We state the generation condition
explicitly and give the dimension argument for the comparison with
another semisimple filtration.
\begin{lemma}[An elementary filtration comparison]\label{lem:rad}
Let $A$ be a finite-dimensional positively graded algebra over a field.
Suppose $A_0$ is semisimple and $A$ is generated by $A_0$ and $A_1$.
For any graded $A$-module $L$ generated by $L_0$ one has
$\rad^i L=\bigoplus_{j\geq i}L_j$.
Suppose further that $L$ is finite-dimensional and that
$F^\bullet L$ is a finite decreasing filtration from $L$ to zero
with $F^0L=L$. If each quotient $F^iL/F^{i+1}L$ is semisimple
and has the same simple multiplicities as $L_i$, then $F^iL=\rad^iL$
for all $i$.
\end{lemma}
\begin{proof}
The ideal $A_{>0}$ is nilpotent and has semisimple quotient, hence is the Jacobson radical.
Generation in degrees zero and one gives $(A_{>0})^i=A_{\geq i}$. Generation of $L$ in degree
zero proves the first assertion. Semisimplicity of the layers gives $(\rad A)F^i\subset
F^{i+1}$ and inductively $\rad^iL\subset F^iL$. Adding the dimensions of the layers from
degree $i$ onwards gives $\dim F^iL=\sum_{j\ge i}\dim L_j=\dim\rad^iL$, as required.
\end{proof}

\section{The radial cover and compatible ideal order}\label{sec:labels}

\begin{lemma}[Noninjective specialization]\label{lem:labels}
For the universal datum of Section~\ref{subsec:cellinput},
the generic fibre of the specialized cell lattice $S_R(\lambda)$
is the simple module with cyclotomic label $\lambda$.
The same conclusion holds for a datum over $\ZZ[\Gamma]$
satisfying (B) and (B$'$) after any specialization to a
characteristic-zero DVR for which $q$ is not a root of unity
and $\rho$ is not an integral power of $q$ in the fraction field.
\end{lemma}
\begin{proof}
Let $A=\QQ[q_B^{\pm1},Q_B^{\pm1}]$. The possible
Jucys--Murphy eigenvalues belong to
\[
 \mathcal C_n=\{\rho q^c,q^c: c\in\ZZ,\ |c|<n\}.
\]
The $2(2n-1)$ displayed monomials with their indicated signs
are pairwise distinct in $A$. Invert their pairwise differences. Standard bitableaux have
distinct joint Jucys--Murphy eigenvalue sequences. At each step, addable boxes in one
component have distinct contents, and the two component spectra are disjoint. Let $c_T(j)$ be
$\rho q^{b-a}$ or $q^{b-a}$ according as the entry $j$ of the bitableau $T$ lies in row $a$,
column $b$ of component one or two. On this localization form the projectors
\[
 E_T=\prod_{j=1}^n
       \prod_{\substack{x\in\mathcal C_n\\x\ne c_T(j)}}
       \frac{Y_j-x}{c_T(j)-x}.
\]
Apply Ariki--Koike seminormal theory \cite{AK} before
passing to the Bonnaf\'e--Jacon modules.
For the generic Ariki--Koike algebra use
\cite[Example~2.16, Definition~3.1, Remark~3.2 and Theorem~3.16]{MathasSeminormal}
for the interpolation idempotents and their central shape sums.
This computation uses the usual cyclotomic tableau basis.
Our interpolation set $\mathcal C_n$ contains all eigenvalues for
each position, so the additional factors act as the identity on the
selected joint eigenspace.
All the idempotent relations and their prescribed actions
on the cell lattices hold over the localization by freeness
and (B$'$). The denominators stay nonzero on
\eqref{eq:radial}. Within one component this follows from
nonconstancy of $q$. A cross-component equality would give
$\rho=q^l$ for an integer $l$. Comparing constant terms gives
$l\equiv m\bmod e$, and comparing logarithmic derivatives gives
$l=\theta$. No such integer lies strictly between $m$ and $m+e$.
This second check is essential at an integral slope.

More generally the two separation assumptions in the lemma
give the same conclusion over any of the indicated fraction
fields. The generic algebra is split semisimple by the
Ariki--Koike criterion, and the projectors select the same simple
blocks with the prescribed dimensions. For an ordered group
use $\QQ[\Gamma]$ in place of the universal ring. The required
differences are nonzero there because their specialized images
are nonzero. Freeness extends the identities from the generic
fibre to the localization, so the conclusion does not require
the group-ring homomorphism to be injective.
\end{proof}

\begin{corollary}[Independence of the ordered-group refinement]\label{cor:refinement}
Fix the universal two-parameter ring and a noncritical chamber. For any two total orders on
its exponent group in that chamber, the radial cell lattices with the same bipartition label
are isomorphic as filtered modules. This assertion holds for any DVR specialization having
split semisimple generic fibre with the prescribed generic labels for both data.
\end{corollary}
\begin{proof}
The companion theorem \cite[Theorem~6.9]{ZhangSemicont} gives both cellular data with the same
transported dominance order and the same generic simple labels before specialization. For the
radial specialization the labels remain the same by Lemma~\ref{lem:labels}. In the more
general case this is assumed. Both integral lower-ideal chains are therefore saturated
lattices in the same generic ideals. Apply Corollary~\ref{cor:two-cell}. The resulting
isomorphism may change the coordinates of the two Gram matrices.
\end{proof}

\subsection{The one-parameter highest-weight cover}
We record the cover construction with its parameter choices to make explicit the labels in the
subsequent transfer. Let $M$ be a sufficiently large positive multiple of $e$, put
\[
 \nu=(M,M-m),\qquad N=2M-m,
\]
and require both Levi block sizes to be at least $n$. Choose integers $0<D<C$ with
$D/C=(\theta-m)/e$. Over the analytic DVR $\CC\{u\}$, take
\[
 \kappa=-e+Cu,\qquad \tau=(Du,0),\qquad s_A=\nu+\tau.
 \tag{4.1}\label{eq:affine}
\]
The cyclotomic parameters in \cite[Sections 5--6]{RSVV} are
\[
 q_A=\exp(-2\pi\mathrm{i}/\kappa),\qquad
 Q_{A,p}=\exp(-2\pi\mathrm{i}(s_A)_p/\kappa).
\]

\begin{lemma}[Radial identity]\label{lem:radial}
The coordinate $t=q_A/\zeta-1$ is a uniformizer, and
\[
 Q_{A,1}/Q_{A,2}=\zeta^m(1+t)^\theta.
\]
\end{lemma}
\begin{proof}
At $u=0$ the ratio is $\zeta^m$. The logarithms with zero constant term satisfy
\[
 \log(q_A/\zeta)=-\frac{2\pi\mathrm{i}Cu}{e\kappa},\qquad
 \log\big((Q_{A,1}/Q_{A,2})/\zeta^m\big)
 =-\frac{2\pi\mathrm{i}(mC+eD)u}{e\kappa}.
\]
Their ratio is $\theta$. Also $q_A'(0)=2\pi\mathrm{i}C\zeta/e^2\ne0$, as required.
\end{proof}

The highest-weight category used below is the finite category $\Aa_R$ of \cite[Section
5]{RSVV}, completed at the parameter in \eqref{eq:affine}. We recall the relevant inputs to
the construction. The projective object $T_{R,n}$ is obtained by the iterated functor from the
vacuum. Its formation and its projectivity over local deformation rings follow from
\cite[Lemma 5.16 and Remark 5.40]{RSVV}. The natural cyclotomic action (the constructions in
Section 8 of that paper) and the projective Hom base-change property \cite[Proposition
2.4(b)]{RSVV} give a map
\[
 \Hh_{s_A,R}\longrightarrow\End_{\Aa_R}(T_{R,n})^{\rm op}
\]
whose residue-field map is the isomorphism of \cite[Corollary 5.38]{RSVV}. Both sides are free
of finite rank, and their ranks are their residue dimensions. Nakayama gives surjectivity, and
equality of ranks over the DVR gives injectivity. The action is therefore an isomorphism
already over the analytic ring. Completion is a flat base change of the finite highest-weight
algebra and its finite projective modules, and commutes with their Hom spaces. The completed
map is thus the same isomorphism over $\CC[[u]]$. Here the only Hom base change used is for
projectives. The residue equivalence will be applied directly over the residue field.

The generic-fibre argument in \cite[Proposition 5.22]{RSVV} uses the absence of non-Levi
integral real roots. Here this condition can be checked on the actual one-dimensional ray. For
a cross-block root the relevant differences are
\[
 \tau_1-\tau_2-j\kappa=je+(D-jC)u,\qquad j\in\ZZ.
\]
They are not constant, and the same holds for a nonzero translation within a block. Thus the
integral root system in the generic fibre is the Levi root system. The linkage argument in
that proof gives singleton parabolic linkage classes. Here $\kappa$ is not a rational
constant, and $\tau_1-\tau_2-j\kappa$ is not an integer constant for any $j$. These are
precisely the conditions used in \cite[Proposition~5.22(b)--(d) and (5.2)]{RSVV}. The
generalized-eigenvalue functors in that proof, constructed by successively adding boxes, have
separated generic residue sequences, by Lemma~\ref{lem:labels}. They identify the standards
appearing in $T_{K,n}$ with the corresponding generic cyclotomic blocks. More explicitly, for
a standard bitableau, the successive generic generalized-eigenvalue functors on the vacuum
have exactly one standard factor at each step, by \cite[Lemma 5.12]{RSVV} and separation of
the addable-box residues. Each resulting standard occurs as a summand of the iterated functor
in the generic semisimple category. Its Jucys--Murphy sequence determines the corresponding
cyclotomic block. For a generic block, the sum of the sequence idempotents over the standard
tableaux of its shape is the central block idempotent (Lemma~\ref{lem:labels}). Hence its
action on $T_{K,n}$ is the projection onto the direct sum of precisely those paths ending at
the given shape, as in (5.2) of the cited proof. This identifies the label of each generic
block by its ordered residue sequences. Every generic standard arises in this way.

Take a projective generator containing $T_{R,n}$ as a summand, by adjoining projective covers
of the finitely many simple labels. Its endomorphism algebra, with opposite convention for
left modules, is denoted by $A_R$. It gives the idempotent $\varepsilon$ corresponding to
$T_{R,n}$ and identifies the functor $\Psi_R=\Hom(T_{R,n},-)$ with the corner functor.

\begin{example}
Take $e=3$, $m=0$, $\theta=3/2$, and $C=2,D=1$. Then $\kappa=-3+2u$, $\tau=(u,0)$ and
$\nu=(M,M)$ for a large multiple $M$ of $3$. The non-Levi expressions are $3j+(1-2j)u$, never
constant for $j\in\ZZ$. Lemma~\ref{lem:radial} gives $\rho=(1+t)^{3/2}$ with
$q=\exp(2\pi\mathrm{i}/3)(1+t)$. The first-order coefficients of the two logarithms are in the
ratio $3/2$ and their full formal ratio is the same.
\end{example}

\subsection{The Iwahori--Matsumoto dictionary}
For a charge or a bipartition write
\[
 s^\star=(-s_2,-s_1),\qquad
 \lambda^\star=((\lambda^{(2)})^{\rm tr},
                 (\lambda^{(1)})^{\rm tr}).
\]
The isomorphism $\IM:\Hh_{s_A}\to\Hh_{s_A^\star}$ of \cite[Section 6.2]{RSVV} sends
\[
 T_i\longmapsto-q_AT_i^{-1},\qquad X_j\longmapsto X_j^{-1}.
\]
This interchanges and transposes the generic labels because a residue $Q_{A,p}q_A^{j-i}$ is
taken to its inverse, with column and row exchanged. Set $U_1=Q_{A,2}^{-1}$ and
$U_2=Q_{A,1}^{-1}$. By Lemma~\ref{lem:radial} the isomorphism from the radial Hecke algebra to
$\Hh_{s_A^\star}$ is
\[
 \iota(g_i)=T_i,\qquad \iota(Y_j)=U_2^{-1}X_j.
\]
Accordingly the exact functor from the affine category to the radial algebra is
\[
 F_R=\iota^*(\IM^{-1})^*\Psi_R.
 \tag{4.2}\label{eq:functor}
\]
It sends the generic standard with label $\lambda^\star$ to the simple with label $\lambda$.
At the residue field \cite[Theorem 6.9]{RSVV} identifies $\Psi_k$ with $\IM^*\KZ\Upsilon$,
where $\Upsilon$ takes the affine standard labelled by $\lambda^\star$ to the Cherednik
standard labelled by $\lambda$. Thus $F_k=\iota^*\KZ\Upsilon$. The residue charge is
$(m-M,-M)$. Translating by $M\in e\ZZ$ gives $s=(m,0)$. The common scaling of the
Jucys--Murphy operators in $\iota$ is essential to this dictionary.

\subsection{The order comparison}
We compare the order on generic blocks with the lower-ideal
order of the cellular datum. We use $c_s,c_\alpha$ and the
inverse quotient with core $\delta_r$ as fixed in
Section~\ref{subsec:cellinput}.

\begin{lemma}[Charged matching implies dominance]\label{lem:dominance}
Suppose the boxes of $\lambda$ can be matched bijectively with those of $\mu$ so that
$c_\alpha(A)\leq c_\alpha(B)$ for every matched pair, where
$c_\alpha(i,j,p)=j-i+\alpha\mathbf1_{p=1}$. Then $\lambda\unlhd_r\mu$.
\end{lemma}
\begin{proof}
Write $\lambda=q_r(\Lambda)$ and $\mu=q_r(M)$ in the ordered
two-quotient convention of \cite[\S\S2.3--2.4]{ZhangSemicont}.
Our components $1,2$ are components $0,1$ there, respectively.
The signs of all content differences are constant in $(r,r+1)$, so
we may take $a=2$ and $b=2r+1$.
The matching hypothesis is precisely that of
\cite[Lemma~6.5]{ZhangSemicont}, which gives $\Lambda\unlhd M$,
equivalently $\lambda\unlhd_r\mu$.
\end{proof}

\begin{example}[A nonempty core]\label{ex:nonemptycore}
Take $n=2$, $\alpha=3/2$ and $r=1$. With core $(1)$ use
beta length four, so the even runner comes first. The contents
are listed in increasing order, and the beta numbers in decreasing
order.
\[
\begin{array}{c|c|c|c}
\text{bipartition}&c_\alpha&\text{beta numbers}&
  q_1^{-1}\ \text{of the label}\\ \hline
((1),(1))&(0,3/2)&(6,3,2,0)&(3,1,1)\\
((2),\varnothing)&(3/2,5/2)&(8,2,1,0)&(5)
\end{array}
\]
For instance, the first line has even beta numbers $6,2,0$
and odd beta number $3$. Its two runner lists are $(3,1,0)$ and
$(1)$, giving $(1)$ on each runner. Matching the contents in
the indicated order gives $(3,1,1)\unlhd(5)$.
\end{example}

The matching in the proof of \cite[Lemma~6.4]{RSVV} for a nonzero standard decomposition
multiplicity pairs boxes $A$ of $\lambda$ and $B$ of $\mu$ with
\[
 c_s(A)-c_s(B)\in e\ZZ,\quad
 p(A)-p(B)-2(c_s(A)-c_s(B))/e\geq0.
\]
The second inequality gives $c_s(A)\le c_s(B)$ since
the component difference is at most one. In case of strict
inequality the difference is at most $-e$. In case of equality
one has $p(A)\ge p(B)$. In both cases adding $\alpha-m\in(0,e)$
to the content in component one preserves the weak inequality.
Thus the matching uses $\alpha=r+1/2$ from \eqref{eq:choices}.
It is independent of the slope $\theta$ in \eqref{eq:affine}.
Lemma~\ref{lem:dominance} gives
\[
 [\Delta(\lambda):L(\mu)]\ne0\ \Longrightarrow\
       \lambda\unlhd_r\mu.                       \tag{4.3}\label{eq:ord}
\]
The same implication holds in the affine finite category with its transported labels by
\cite[Theorem 6.9]{RSVV}. For the highest-weight structure, a composition factor $L(\mu)$ of
$\Delta(\lambda)$ requires $\mu\leq_{\mathrm{hw}}\lambda$. By \eqref{eq:ord} the corresponding
BGG relations point in the opposite direction from $\unlhd_r$. Since the BGG order can be used
for the highest-weight structure by \cite[Remark 5.9]{RSVV}, a linear extension in increasing
$\unlhd_r$ gives a maximal-first heredity order. Property (B) supplies the corresponding
cellular lower-ideal order. Section~\ref{sec:application} applies the integral comparison to
these two orders.

\section{Reduction of the radial problem}\label{sec:application}
We apply Theorem~\ref{thm:transfer} to the affine cover
\eqref{eq:functor}. The compatible order and the label comparison
supply the hypotheses needed for the original cellular forms.
Compare \cite[Proposition~3.4]{WadaJantzen} for the cyclotomic
Schur functor and \cite[\S4.6]{CGG} for the comparison with
Knizhnik--Zamolodchikov images.

\begin{theorem}\label{thm:reduction}
For the universal cellular datum of Section~\ref{subsec:cellinput}, for every choice in
\eqref{eq:choices} and the unramified radial deformation \eqref{eq:radial}, the original
cellular Jantzen filtration is the image under $F_k$ of the affine standard Jantzen filtration
along \eqref{eq:affine}. For each surviving label $\mu$ one has
\[
 \sum_i[J^iS(\lambda)/J^{i+1}S(\lambda):D(\mu)]z^i
 =
 \sum_i[J^i\Delta_{\Aa}(\lambda^\star)/
 J^{i+1}\Delta_{\Aa}(\lambda^\star):L_{\Aa}(\mu^\star)]z^i .
 \tag{5.1}\label{eq:reduced}
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:labels}, the cover and labelling in Section~\ref{sec:labels}, and
\eqref{eq:ord} to apply Theorem~\ref{thm:transfer}. The change of coordinate of
Lemma~\ref{lem:radial} is unramified and hence preserves the indexing of the filtration. The
statement on surviving simple labels follows from the last part of Theorem~\ref{thm:transfer}.
\end{proof}

\begin{example}[The labels of a one-box standard]\label{ex:onebox}
Take $n=1$, $e=3$, $m=0$ and $\theta=3/2$, so we may use
$C=2$, $D=1$ and $\nu=(M,M)$ for a sufficiently large multiple
$M$ of $3$. Put $x=((1),\varnothing)$ and
$y=(\varnothing,(1))$. Here $x^\star=y$, $y^\star=x$.
The lower cell $y$ has form $(1-(1+t)^{3/2})/Q_B$ of order one,
while the upper cell $x$ has form $1$. Both give the same residual
simple $D(x)$, since the two roots of $Y_1$ coincide at $t=0$.
Thus \eqref{eq:reduced} reads
\[
 \sum_i[J^i\Delta_{\Aa}(x)/J^{i+1}\Delta_{\Aa}(x):
 L_{\Aa}(y)]z^i=z .
\]
The surviving affine simple in this identity carries the label
$y$, even though the cellular column is indexed by $x$.
\end{example}

The right-hand side of \eqref{eq:reduced} is a standard-module valuation filtration. The next
two sections compute it using the geometry of the affine flag and a graded Kazhdan--Lusztig
comparison.

\roomfor{10}
\section{Relative-direction localization and Jantzen polynomials}\label{sec:geometry}

\subsection{A relative boundary function and the finite-level comparison}
Work first with $\widehat{\mathfrak{sl}}_N$, retaining its degree derivation for weight-space
calculations. Let $\xi+\widehat\rho$ be integral and antidominant of negative shifted level.
Let $w\in X^J_I$, where $W_I$ is the stabilizer of $\xi+\widehat\rho$. Fix an integral
dominant affine weight $\eta$ with
\[
 \langle\eta,\alpha_j^\vee\rangle=0\ (j\in J),
 \qquad \langle\eta,\alpha_j^\vee\rangle>0\ (j\notin J).
 \tag{6.1}\label{eq:eta}
\]
Put $R=\CC[[u]]$, $R_h=R/(u^h)$ and $\xi_{w,u}=w\cdot\xi+u\eta$. Let $M_{R_h}^J(\xi_{w,u})$ be
the deformed parabolic Verma with this highest weight, and $DM_{R_h}^J(\xi_{w,u})$ its
restricted $R_h$-dual. The deformation leaves the derived Levi highest weight integral and
fixed. We may and do take $\eta(\partial)=0$ since adding a scalar multiple of the null root
changes only the eigenvalue assigned to the degree derivation, and the simultaneous shift of
this scalar on the standard and its dual does not change the canonical pairing or its
valuation filtration.

\begin{lemma}[Exact finite thickenings]\label{lem:thicken}
Let $E$ be an additive exact $\CC$-linear functor on abelian categories and let $\mathscr L_h$
be an $R_h$-object such that multiplication by $u^i$ identifies $\mathscr L_h/u^{h-i}\mathscr
L_h$ with $u^i\mathscr L_h$. These identifications and all reductions are preserved by $E$. If
$E(\mathscr L_h)$ has locally finite Cartan action and finite generalized weight spaces, with
$u$ commuting with the Cartan, its generalized weight spaces are free $R_h$-modules with ranks
given by the residual weight spaces.
\end{lemma}
\begin{proof}
The functor transports the action of $R_h$ and commutes with images and kernels of its
endomorphisms. In a locally finite Cartan module generalized weight spaces form an exact
direct-summand decomposition. For any such finite-dimensional space $V$ of $E(\mathscr L_h)$
the asserted identifications give $\dim u^{h-1}V=\dim V/uV$. In the Jordan form of the
nilpotent endomorphism $u$, the two dimensions count blocks of length $h$ and all blocks,
respectively. Thus every block has length $h$, proving freeness.
\end{proof}

\begin{lemma}[Relative boundary function]\label{lem:boundary}
On the enhanced closure $\overline Y_w^\dagger$ there is a regular function $f_{w,\eta}$ whose
zero set is exactly $\overline Y_w^\dagger\setminus Y_w^\dagger$, and
\[
 f_{w,\eta}(qg t^{-1}N_+)
 =e^{w^{-1}\eta}(t)f_{w,\eta}(gN_+)
 \qquad(q\in Q_J',\ t\in T).
\]
Here $Q_J'$ is the derived subgroup of $Q_J$. The embedding $Y_w^\dagger\hookrightarrow
X^\dagger$ is locally closed affine.
\end{lemma}
\begin{proof}
Let $V(\eta)$ be the integrable highest-weight representation with highest vector $v_\eta$. By
\eqref{eq:eta}, the stabilizer of $\eta$ in the Weyl group is $W_J$ and $Q_J'$ fixes $v_\eta$.
In the finite-dimensional Demazure module generated by $\dot w^{-1}v_\eta$ under the positive
Borel choose a linear functional $\ell_w$ which is $1$ on the extremal generator and
annihilates the higher weights. The matrix coefficient
\[
 f_{w,\eta}(gN_+)=\ell_w(g^{-1}v_\eta)
\]
is regular on the enhanced closure. We detail the zero-set argument, since the weight is
singular on $J$. For a parabolic orbit $Y_{w'}$ in the closure, the minimal representative of
the right coset $w'^{-1}W_J$ determines the same extremal weight and Demazure module of
$V(\eta)$ as $w'^{-1}$. The Demazure inclusions for these cosets show that $g^{-1}v_\eta\in
V_{w^{-1}}(\eta)$ on the inverse image of the closure.
For $Y_{w'}\ne Y_w$, let $x'$ and $x$ be the minimal representatives
of $w'^{-1}W_J$ and $w^{-1}W_J$, respectively. Then $x'<x$.
Since $W_\eta=W_J$, the parabolic criterion of
\cite[Proposition~3.4, arXiv v3]{BessonHong}
(see also the reference there to \cite[Exercise~7.1.E.4]{Kumar})
excludes the extremal weight $x\eta=w^{-1}\eta$ from
$V_{x'}(\eta)=V_{w'^{-1}}(\eta)$.
The extremal weight space is one-dimensional. Thus $\ell_w$ vanishes there. On $Y_w^\dagger$,
write $g=q\dot wb$ with $q\in Q_J$ and $b\in B$. The vector $v_\eta$ spans a $Q_J$-stable
line, fixed by $Q_J'$, and the projection of $b^{-1}\dot w^{-1}v_\eta$ to its extremal line is
nonzero because positive-root operators only raise the weight, and the torus acts by a nonzero
scalar. This proves nonvanishing throughout the open orbit, as well as the right
$N_+$-invariance and the asserted semi-invariance. The map $g\mapsto g^{-1}v_\eta$ is regular
into the finite-dimensional Demazure module on this inverse image, as in \cite[Lemma
5.1]{Shan}. Its invariant matrix coefficient descends to the torsor. The complement of the
zero set is principal open in the enhanced Schubert closure. Its inclusion in the closure is
affine, and composition with the closed inclusion of the closure gives the required affine
embedding, including at the admissible finite stages of \cite[Appendix A.1--A.2]{Shan}.
\end{proof}

We adapt \cite[Proposition~5.4, Remark~6.7 and Appendix~B]{Shan}
to the weight of \eqref{eq:eta}. The comparison has to respect
reduction in $h$ and the normalization on the highest line.
\begin{theorem}[Relative finite-level comparison]\label{thm:relative}
Use the geometry and residual localization of Section~\ref{subsec:geomprelim}. Let $\mathscr
B_h=\mathscr B_w^\xi\otimes f_{w,\eta}^*\mathscr I_h$ on $Y_w^\dagger$, where $\mathscr I_h$
is the logarithmic system on $\CC^\times$ over $R_h$ with generator $x^u$. Write
$j:Y_w^\dagger\hookrightarrow X^\dagger$. For all $h\geq1$,
\[
 \Gamma(j_!\mathscr B_h)\cong M^J_{R_h}(\xi_{w,u}),\qquad
 \Gamma(j_*\mathscr B_h)\cong DM^J_{R_h}(\xi_{w,u}).
 \tag{6.2}\label{eq:relative}
\]
The morphism induced by $j_!\to j_*$ equals the normalized standard--costandard map up to an $R_h$-unit.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:boundary}, the logarithmic system is defined on the open orbit and the
extension functors have fixed finite Schubert support. It is locally free over $R_h$ with each
$u$-adic layer the residual system. Give the logarithmic system the weak $T$-equivariant
structure with invariant logarithmic generator. The right-action semi-invariance in
Lemma~\ref{lem:boundary} means that each fixed torus element acts on the defining function by
a nonzero scalar. Consequently the pulled-back logarithmic differential is preserved under
this action, and the lift fixing its generator is algebraic and satisfies the group law. If
$\pi_Y:Y_w^\dagger\to Y_w$ is the torsor projection, its right infinitesimal character on the
invariant sheaf $(\pi_{Y,*}\mathscr B_h)^T$ is shifted by $-u w^{-1}\eta$. On the invariant
sheaf the right Cartan relation is
\[
 H+\xi(H)+u(w^{-1}\eta)(H)=0
 \qquad(H\in\mathfrak t).
\]
This is obtained by differentiating the semi-invariance in Lemma~\ref{lem:boundary} with the
right-module convention. Compare \cite[Lemma 5.3]{Shan}. In particular the maximal ideal of
the fixed residual monodromy character has $h$-th power zero. The finite thickenings thus lie
in the original generalized-monodromic category at $\xi$, and the exact localization of
\cite[Proposition~4.1(b)]{Shan} applies to them. The argument does not invoke localization at
the generic, nonintegral deformed parameter.

For the ordinary-cell calculation let $v=aw$ for $a\in W_J$, and $\mathscr A_{v,h}$ be the
restriction to $X_v^\dagger$. The ordinary chart writes $gN_+=n\dot vt^{-1}N_+$ with $n$ in
the Borel unipotent, which lies in $Q_J'$. We use the section $n\dot vN_+$ of the torsor on
this cell. In its product trivialization the pulled-back logarithmic system
is constant in the affine-cell coordinates because
its defining function satisfies
\[
 f_{w,\eta}(n\dot vt^{-1}N_+)
   =f_{w,\eta}(\dot vN_+)e^{w^{-1}\eta}(t).
\]
In particular the logarithmic connection in the tangential affine coordinates is unchanged.
Only the vertical Euler operators on the torus acquire the scalar character determined by
\eqref{eq:eta}. The symbol $f_{w,\eta}^u$ denotes a formal generator of the pulled-back
logarithmic module. On this chart choose the density and twisting-line sections of
\cite[Appendix B.1, Step 1]{Shan}, and multiply the distinguished section by $f_{w,\eta}^u$.
Denote the resulting section of the completed ordinary star extension by $\vartheta_{v,h}$.

Use the chart and finite-stage notation of
Section~\ref{subsec:geomprelim}. Write $\Pi^-$ for the negative roots, $\mathfrak
n^-(\Pi^-\cap v(\Pi^-))$ for their transverse-root subalgebra, and $\mathfrak n_l^-$ for the
negative-root tail used in that quotient, with $l$ sufficiently large. The PBW map on the
chart is
\[
\begin{split}
 &(j_l^y)^*i_{v,l,*}\mathcal O_{X_v}
 \otimes_{\CC}U\big(
 \mathfrak n^-(\Pi^-\cap v(\Pi^-))/\mathfrak n_l^-\big)
 \otimes_{\CC}R_h\\
 &\hspace{7mm}\longrightarrow
 (j_l^y)^*i_{v,l,*}(\mathscr A_{v,h})^\dagger,\qquad
 b\otimes p\otimes r\longmapsto
 \big((\vartheta_{v,h}\cdot b)\cdot\delta_l(p)\big)r .
\end{split}
\]
Here the superscript $\dagger$ on a geometric module means its invariant sheaf on the base of
the enhanced torsor, as in \cite[Section~3.4]{Shan}. The map is the local normal-direction PBW
map of Lemma B.1, Step 2, using the new logarithmic section. Its reduction at $u=0$ is the
ordinary PBW map of Proposition A.1. The source is free over $R_h$ at its stalks, and the
target inherits the multiplication-by-$u^i$ identifications from the locally $R_h$-free
logarithmic module by exact star extension, restriction and passage to invariants for the weak
torus action (the invariant summand of a rational torus representation is exact). The
displayed map is $R_h$-linear. On the $u$-adic quotients it is therefore the undeformed PBW
isomorphism, by the multiplication-by-$u^i$ identifications. Finite induction proves that the
sheaf map is an isomorphism. This argument does not assume flatness of an inverse limit.

For the character, let $t_0\in T$ act by left multiplication on the ordinary chart. Moving
$t_0$ past $\dot v$ gives
\[
 t_0n\dot vt^{-1}
   =(t_0nt_0^{-1})\dot v\bigl(t\,v^{-1}(t_0)^{-1}\bigr)^{-1}.
\]
Consequently $f_{w,\eta}$ is multiplied by the character $e^{-v(w^{-1}\eta)}(t_0)$.
Differentiating the logarithmic tensor factor with the right-module convention of \cite[Lemma
5.3]{Shan} changes its contribution to the highest character by $+uv(w^{-1}\eta)=u\eta$, since
$v=aw$ with $a\in W_J$ and $a\eta=\eta$. The tangent-coordinate functions and transverse
differential monomials retain their original Cartan weights, by the Cartan commutator. The
chart calculation in Lemma B.1, Step 2 (its equations (B.2)--(B.3)), consequently gives the
Cartan module
\[
 U(\mathfrak n^-/\mathfrak n_l^-)\otimes
 R_h(v\cdot\xi+u\eta).
 \tag{6.3}\label{eq:PBW}
\]
The calculation \eqref{eq:PBW} is the finite-stage Cartan character calculation of
\cite[Appendix A.4, (A.4), and Lemma B.1, Step 2]{Shan}. We may choose $y=v$. Indeed the
ordinary cell is contained in the opposite chart $V^v$, since the unipotent root subgroup
product $N_v$ parametrizing $X_v$ satisfies $v^{-1}N_vv\subset N_-$, where $N_-$ is the
negative unipotent group. Its image therefore lies in $V_l^v$ at every admissible stage. The
ordinary star extension factors through the open immersion of that chart. The sections on the
finite stage are the sections of the star extension on the chart, by composition of direct
images for the open immersion (which is affine). The normal-direction PBW map above is
independent of the twist on reduction. Its deformed torus character was computed explicitly.
In particular the generalized $v\cdot\xi$-weight space of these sections is free of rank one
over $R_h$, with full Cartan character $v\cdot\xi+u\eta$, since every nonconstant PBW monomial
has strictly negative root weight. Only this highest-line calculation at a finite stage is
needed. This avoids asserting any new flatness or base-change result for infinite completed
sections. In particular no additional torus weight arises from the coefficient monomials
because the density and twisting factors already account for the residual highest character,
while the logarithmic factor contributes exactly the character computed in the preceding
paragraph. This is the point at which the argument generalizes the level-only deformation in
Shan's Lemma B.1.

Put $C_h=\Gamma(i_{v,*}\mathscr A_{v,h})$. Exactness of star extension and of $\Gamma$
identifies the successive $u$-adic layers of $C_h$ with the ordinary residual costandard by
\cite[Proposition 4.2(b)]{Shan}. Local finiteness for the Cartan is extension-closed. Over its
Noetherian enveloping algebra, the intersection of a cyclic module with a locally finite
submodule is finitely generated and therefore finite-dimensional, while its image in a locally
finite quotient is finite-dimensional. The generalized weight functors are consequently exact
on these finite extensions. Lemma~\ref{lem:thicken} makes each generalized weight space of
$C_h$ free over $R_h$, with the usual ordinary Verma rank. In particular its generalized
highest line is free of rank one, although this argument by itself does not yet determine its
Cartan character over $R_h$.

The inclusion of actual sections into completed sections in \cite[Appendix A.3, (A.2)]{Shan}
is obtained from inclusions at finite stages, by taking the indicated limits. The finite-stage
maps are functorial in the coefficient module. At the residue level a nonzero highest-line
vector has nonzero projection to some sufficiently large finite stage, since the completion is
an inverse limit of these sections. Fix such a stage, increasing its index if needed for the
calculation \eqref{eq:PBW}. A nonzero projection stays nonzero at any later stage by
compatibility. The finite-stage projection from $C_h$ is $R_h$-linear and Cartan-equivariant
since the torus normalizes the negative-root tail used in forming the quotient, and the Cartan
action in the chart is its infinitesimal action with the prescribed twist. Functoriality for
the coefficient map $R_h\to R_1$ gives the commutative reduction square with the projection of
$C_1$. On the generalized highest lines it is a homomorphism of free rank-one $R_h$-modules
whose residue is nonzero, hence is an isomorphism. This determines the full highest-line
character $v\cdot\xi+u\eta$ without requiring equality of actual and Cartan-finite completed
sections, or a base-change theorem for infinite inverse limits. The use of the finite stage
here is only to detect the scalar by which each Cartan element acts on a free rank-one
lattice. For the full affine module we now use exactness and the universal property of the
Verma module.

The restricted $R_h$-dual of $C_h$ now has the required highest line and free ordinary Verma
weight ranks. The universal ordinary Verma map to this dual sends a highest generator to a
generator of that line. It is an isomorphism modulo $u$ by \cite[Proposition~4.2(b)]{Shan}.
Nakayama and equality of free ranks at each weight give an isomorphism at level $h$. Thus
$C_h$ is the desired ordinary costandard.

For $v=w$ the ordinary shriek sections likewise have free weight spaces of the ordinary Verma
ranks by exactness and \cite[Proposition~4.2(a)]{Shan}. The morphism to the star sections on
the generalized highest line is a map of free rank-one modules whose reduction is nonzero. The
residual image is the nonzero simple of \cite[Proposition~4.2(c)]{Shan} since $w$ is a
shortest right representative. Hence the morphism on the highest line is a unit, and its
Cartan character is exactly the deformed character of the star sections. The universal
ordinary Verma morphism and the weightwise Nakayama argument show that the ordinary shriek
sections are the ordinary deformed Verma. In particular the identification preserves the
highest-weight character over $R_h$.

For the parabolic step apply the adjunction maps of \cite[Lemma 4.4, (B.11)--(B.13)]{Shan} to
the restriction of $\mathscr B_h$ to the open ordinary cell $X_w^\dagger$. Reduction on every
$u$-adic layer is the undeformed surjection for shriek and injection for star. Their deformed
analogues have the same properties by finite devissage, since the extension and restriction
functors used here are exact. After applying $j_!$, respectively $j_*$, and exact $\Gamma$,
one obtains a surjection from the ordinary standard and an injection into the ordinary
costandard. The target of the surjection is locally finite for the derived finite Levi because
the residual layers are the parabolic standard by \cite[Proposition~4.6(b)]{Shan}, and local
finiteness for a finite-dimensional Lie algebra is extension-closed by the Noetherian
cyclic-module argument above. Its highest generator has fixed nonnegative integral Levi coroot
eigenvalues $m_i$ because $\eta$ annihilates these coroots. The relations $f_i^{m_i+1}v=0$
follow from finite-dimensional $\mathfrak{sl}_2$ representation theory over $\CC$, applied to
its locally finite cyclic $\mathfrak{sl}_2$-module. Thus the ordinary Verma surjection factors
through the deformed parabolic Verma. Its reduction is the residue isomorphism of
\cite[Proposition~4.6(b)]{Shan}, and both sides have the same free ranks at each weight.
Nakayama proves the shriek identification.

For the star injection, the weight maps split over $R_h$ by freeness and injectivity modulo
$u$. Taking restricted duals gives a surjection from the ordinary Verma. The target is locally
finite for the derived Levi. Its residual layers are restricted duals of locally finite Levi
modules with finite weight spaces, hence locally finite, and this property is
extension-closed. The same highest-line relations and weightwise Nakayama give the second
identification of \eqref{eq:relative}. By \cite[Proposition~4.6(c)]{Shan} the localized
canonical map is nonzero on the residual highest line. Since a map from the standard is
determined by that line, it differs from the normalized contravariant map by a unit. Choose
generators of the standard's highest line and of the highest line of the dual of the
costandard successively by lifting along $R_{h+1}\to R_h$. These are free rank-one lattices
with surjective reduction maps. This makes both identifications, and hence their comparison
units, compatible with all reductions. The units have no effect on filtration preimages or
stabilized cokernels.
\end{proof}

\subsection{Stabilization and the graded character}

Compare the kernel and cokernel identification in
\cite[proof of Proposition~5.5, (5.8)]{Shan}. We also need a bound
on the elementary exponents that is uniform over weight spaces.
\begin{lemma}[Uniform stabilization and degree]\label{lem:coker}
Let $\phi:L\to M$ be a map of equal-rank finite free modules over $\CC[[u]]$. In a Smith
basis, a nonzero elementary divisor $u^a$ contributes $\min(h,a+1)$ to the $\CC$-dimension of
$\operatorname{coker}(u\phi\bmod u^h)$, and a zero diagonal entry contributes $h$. In
particular, an elementary exponent zero contributes one for every $h$. If the reduction maps
of these finite cokernels are isomorphisms for $h\geq h_0$, then $\phi$ is injective and every
elementary exponent satisfies $a+1\leq h_0$. In this case put $\Pi=M/u\phi(L)$. The map
\[
 L/uL\longrightarrow\ker(u:\Pi\to\Pi),\quad
 \bar x\longmapsto\overline{\phi(x)}
\]
is an isomorphism that sends $J_\phi^i$ to $\ker u\cap u^i\Pi$.
\end{lemma}
\begin{proof}
The cokernel assertion follows immediately from the Smith diagonal decomposition, also
allowing a zero diagonal entry. Stabilization excludes zero entries and gives the asserted
bound on the other entries. Since $M$ is torsion-free, $uy\in u\phi(L)$ is equivalent to
$y\in\phi(L)$. Thus $\ker u=\phi(L)/u\phi(L)$, and its intersection with $u^i\Pi$ is
represented by $(\phi(L)\cap u^iM)+u\phi(L)$. Under the displayed map this is exactly the
filtration in \eqref{eq:J}.
\end{proof}

\begin{example}
For $\phi=\operatorname{diag}(1,u,u^3)$ the stable cokernel of $u\phi$ is
\[
 R/(u)\oplus R/(u^2)\oplus R/(u^4).
\] The dimensions of the filtration subspaces $J^i$ are $3,2,1,1,0$ for $i=0,1,2,3,4$. In
particular the layer dimension polynomial is $1+z+z^3$. Using the cokernel of $\phi$ instead
would incorrectly remove the degree-zero contribution and shift the others.
\end{example}

\begin{lemma}[Inverse spherical expansion]\label{lem:inverse}
For longest left $W_J$-coset representatives $x,y$,
\[
 m_J^{w_Jx,w_Jy}(z)
 =\sum_{a\in W_J}(-z)^{\ell(a)}Q_{ax,y}^{\rm inv}(z).
 \tag{6.4}\label{eq:inverse}
\]
\end{lemma}
\begin{proof}
Use the spherical embedding $M_v\mapsto\underline H_{w_J}H_v$ and $\underline
M_v\mapsto\underline H_{w_Jv}$ \cite[Appendix~A, p.~12 of arXiv v2]{Gruber}. Since $x$ is
longest in its left coset,
\[
 \underline H_{w_J}H_{w_Jx}
    =\sum_{a\in W_J}z^{\ell(a)}H_{ax}.
\]
Insert the signed ordinary inverse expansion from Section~\ref{subsec:klprelim}. The
coefficient of $\underline H_y$ is $(-1)^{\ell(x)+\ell(y)}$ times the right side of
\eqref{eq:inverse}, since $\ell(ax)=\ell(x)-\ell(a)$. Expanding instead in the inverse
spherical basis gives the same sign times the left side.
\end{proof}

We use the geometric argument of
\cite[Propositions~5.5 and 6.1, Theorem~6.4 and Remarks~6.6--6.7]{Shan}
with the direction in \eqref{eq:eta}. For the singular parabolic
result in finite type, compare \cite[Theorem~5.7, arXiv v1]{Xiao}.
\begin{theorem}[Relative-direction Jantzen character]\label{thm:Jrad}
For the negative-level derived affine parabolic category, the Jantzen polynomial along a
direction satisfying \eqref{eq:eta} is
\[
 \sum_{i\geq0}
 [J^iM_x^J/J^{i+1}M_x^J:L_y]z^i
 =m_J^{w_Jx,w_Jy}(z)
 \quad(x,y\in X^J_I).
 \tag{6.5}\label{eq:affJ}
\]
On every finite standard-Koszul truncation containing the standard, the Jantzen filtration
equals its radical filtration.
\end{theorem}
\begin{proof}
Let $\psi_h:j_!\mathscr B_h\to j_*\mathscr B_h$ be the geometric canonical map and write
$\Pi_h=\operatorname{coker}(u\psi_h)$. Beilinson's stabilization, in the form used in
\cite[Section 5.5, (5.3)--(5.5)]{Shan}, supplies an $h_0$ for which the reduction maps
$\Pi_{h+1}\to\Pi_h$ are isomorphisms for all $h\geq h_0$. Here stabilization is applied on the
fixed finite support before taking global sections. Let $\Pi_{\rm geom}$ be this stable
cokernel. Theorem~\ref{thm:relative}, with its compatible highest-line identifications,
identifies $\Gamma(\psi_h)$ with the reduction of the normalized canonical map $\phi$ up to a
compatible unit. Rescaling one identification by that unit makes the maps agree. It neither
changes $u\phi(L)$ nor changes any filtration preimage.

For each generalized weight, write $L$ and $M$ for the finite free standard and costandard
weight lattices. Exactness of $\Gamma$ identifies the reduction maps for $\Pi_h$ at that
weight with those for $\operatorname{coker}(u\phi\bmod u^h)$. Lemma~\ref{lem:coker} thus
proves that $\phi$ is injective on every weight and gives the common bound $h_0-1$ on the
elementary exponents. The sections of $\Pi_{\rm geom}$ at this weight identify with
$M/u\phi(L)$.

We next identify the embedding of the residual standard in this cokernel. In the geometric
construction the map $\alpha:j_!\mathscr B_1\to\Pi_{\rm geom}$ in \cite[(5.5)]{Shan} is
induced by $\psi_h$ modulo $u\psi_h$. Indeed, changing a lift in $j_!\mathscr B_h$ by an
element of $u j_!\mathscr B_h$ changes its image by an element of $u\psi_h(j_!\mathscr B_h)$.
Applying $\Gamma$, which preserves these quotients and the induced map, identifies
$\Gamma(\alpha)$ weightwise with
\[
  L/uL\longrightarrow M/u\phi(L),\qquad
  \bar x\longmapsto[\phi(x)].
\]
By Lemma~\ref{lem:coker} this is exactly the embedding into $\ker u$ that carries $J^i$ to
$\ker u\cap u^i(M/u\phi(L))$. Exactness also preserves the intersections defining the
geometric filtration. This proves equality of the filtered subobjects. The uniform bound comes
from stabilization on the fixed geometric support.

To compare with weights, work on the fixed finite Schubert closure and its enhanced
$T$-torsor. The function $f_{w,\eta}$ has precisely the required nonvanishing locus there by
Lemma~\ref{lem:boundary}. The supported-category construction of \cite[Remark 4.2.2(iii)]{BB}
permits local extensions to smooth ambient varieties and ensures independence of the
extension. The shriek and star extensions on the enhanced space, their natural map and the
kernel and image constructions can be considered after forgetting weak equivariance, an exact
faithful operation. At residue the integral twist is the translation by the line bundle in
\cite[Section 3.5, (3.10)--(3.11), Appendix A.5]{Shan}. Its pullback to the enhanced space has
the tautological trivialization, which removes the twist as an ordinary differential module
but retains the equivariant character. The underlying residual open module is thus the density
module corresponding to the constant variation on the smooth enhanced stratum. In a local
trivialization of the torsor the boundary function is a function of the base point times an
invertible torus character. We apply the weight comparison on the enhanced space.

For completeness, the complex weight comparison needed here can be obtained directly from the
monodromy description. Write $P$ for the polarizable pure Hodge module of weight $b$ on the
open locus and $M=j_{!*}P$ for its pure intermediate extension. Let $\Psi=\psi_{f,1}M$ be the
perverse-normalized unipotent nearby cycles, with logarithm of monodromy $N:\Psi\to\Psi(-1)$.
The maximal extension $\Xi$ of the underlying differential module is the stabilized cokernel
of $u\psi_h$. The exact sequences in \cite[Lemma 4.2.1(ii)$'$, Remark 4.2.2(ii)]{BB} identify
$j_!P$ with $\ker u$ in $\Xi$, and identify $u\Xi$ with the underlying unipotent nearby
cycles. On the latter, $u$ corresponds to $N$ up to a nonzero scalar after forgetting Tate
twists. Consequently for $i\geq1$ the filtration on the underlying objects satisfies
\[
 J^i=\ker N\cap\operatorname{im}N^{i-1}\ \subset\ \ker N
       =\ker(j_!P\longrightarrow j_{!*}P).
\]
The boundary kernel identification is compatible with mixed Hodge modules. Indeed, the
enhanced closure is reduced and irreducible, and the boundary function is nonzero on its dense
open stratum, so it is a nonzero divisor. The module $M$ is the intermediate extension of the
constant polarizable variation on that smooth stratum, and has neither a subobject nor a
quotient supported on the boundary. Write $i$ for the closed inclusion of the zero locus. The
nearby- and vanishing-cycle sequences (cf.\ \cite[(1.19.1)--(1.19.2)]{SaitoIntro}) identify
\({}^p H^{-1}(i^*M)\) with the kernel of the canonical map $\Psi\to\varphi_{f,1}M$. The
variation map $\varphi_{f,1}M\to\Psi(-1)$ is injective by the dual localization sequence,
since $M$ has no boundary-supported subobject. The composition of the canonical and variation
maps is $N$ up to normalization. Thus the localization triangle gives the weight-strict exact
sequence
\[
 0\longrightarrow i_*\ker N\longrightarrow j_!P\longrightarrow M\longrightarrow0.
\]
Here the boundary identification uses the natural nearby-cycle maps in the maximal extension
construction, with the closed direct image implicit in the formula for $J^i$ above. By
\cite[Section 1.19]{SaitoIntro}, the weight filtration of $\Psi$ is the monodromy filtration
centered at $b-1$, since $M$ is pure of weight $b$ with no boundary-supported summand. In the
monodromy-string description of that filtration, the bottom of a string of length $a+1$ has
weight $b-1-a$ and belongs to the image of $N^a$ but not that of $N^{a+1}$ within the string.
Consequently
\[
 W_{b-i}(\ker N)=\ker N\cap\operatorname{im}N^{i-1}\qquad(i\geq1),
\]
the kernel identity of \cite[Lemma 4.1.1]{BB} with center $b-1$ (images and intersections are
read on underlying objects). Since $M$ is pure of weight $b$, strictness gives
$J^i=W_{b-i}(j_!P)$ for $i\geq1$. Also $J^0=W_b(j_!P)=j_!P$, since $j_!$ preserves the upper
weight bound. If the boundary is empty the positive layers and the nearby cycles are both
zero. This proves the complex comparison used in \cite[Proposition 6.1]{Shan} for the present
boundary function.

Now let $\pi:\overline Y_x^\dagger\to\overline Y_x$ be the torsor projection and $d=\dim T$.
The Cartesian open-immersion square identifies the underlying residual shriek extension on the
torsor with the smooth pullback, shifted by $d$, of the corresponding base shriek extension.
The pullback shifts all weights by $d$ and is exact, so it carries the weight filtration with
this index shift. On the enhanced open stratum $b=\ell(x)+d$. Hence $W_{b-i}$ corresponds to
the base bound $\ell(x)-i$. Equality of the subobjects can be checked on underlying
differential modules since both the equivariance-forgetful functor and smooth surjective
pullback are faithful exact functors on the respective objects (with the dimension shift in
the perverse convention). No faithfulness of the singular global-section functor is needed.

Use the weight-character coefficient recalled in Section~\ref{subsec:geomprelim}. The simple
labelled by $y$ contributes its weight factor $q_{\rm H}^{\ell(y)/2}$. The $i$-th Jantzen
quotient contributes $q_{\rm H}^{(\ell(x)-i)/2}$. Dividing by $q_{\rm H}^{\ell(x)/2}$ and
setting $z=q_{\rm H}^{-1/2}$ gives
\[
 \sum_{a\in W_J}(-z)^{\ell(a)}Q_{ax,y}^{\rm inv}(z),
\]
because $\ell(ax)=\ell(x)-\ell(a)$. Exact localization sends the surviving simple IC objects
to $L_y$ and the other ones to zero by \cite[Proposition~4.6(c)]{Shan}. This proves
\eqref{eq:affJ} by Lemma~\ref{lem:inverse}. In particular singular weights introduce no change
of the exponent convention.

The pure weight layers are semisimple. Their images are semisimple because each geometric
simple has simple or zero image. Formula \eqref{eq:gruber} identifies the right side of
\eqref{eq:affJ} with the graded multiplicity in the normalized Koszul lift. As the standard in
this lift is generated in degree zero, Lemma~\ref{lem:rad} shows that the grading filtration
of that lift equals its radical filtration. The semisimple Jantzen layers and equality of the
degree-wise multiplicities give equality of the two filtrations.
\end{proof}

\begin{example}[Monodromy strings and filtration indices]
Consider a nilpotent operator $N$ with Jordan strings of lengths $1$ and $3$, with bases $v$
and $w_0,w_1,w_2$ satisfying $Nv=Nw_0=0$ and $Nw_j=w_{j-1}$ for $j=1,2$. For the monodromy
filtration centered at $b-1$, the bottom vectors $v,w_0$ have weights $b-1,b-3$. The identity
$W_{b-i}(\ker N)=\ker N\cap\operatorname{im}N^{i-1}$ is illustrated by
\[
\begin{array}{c|c|c}
i&\ker N\cap\operatorname{im}N^{i-1}&\text{weights}\\ \hline
1&\langle v,w_0\rangle&b-1,b-3\\
2&\langle w_0\rangle&b-3\\
3&\langle w_0\rangle&b-3\\
4&0&\text{none}
\end{array}
\]
Thus the boundary contributions in the positive Jantzen layers occur in degrees $1$ and $3$.
This is the linear-algebra weight convention used in the proof of Theorem~\ref{thm:Jrad}.
\end{example}

\subsection{Application to the radial affine standards}
We explain the precise weight and duality dictionary for the ray of Section~\ref{sec:labels}.
At the residue, for each fixed trace and residue multiset there is an antidominant
representative of the shifted weight. Indeed, if the largest coordinate $b$ and the smallest
coordinate $a$ differ by more than $e$, replace them by $b-e,a+e$ and repeat. This is a
root-lattice affine translation and decreases the sum of squares by $2e(b-a-e)>0$ on integer
tuples. Sorting the resulting entries gives a tuple of spread at most $e$. It is in the closed
negative-level antidominant alcove. The trace-zero projection preserves coroot differences.
After trace-zero projection the Euclidean coordinates need not be integers, but the finite
coroot pairings are integral and the affine coroot pairing is integral because the shifted
level is $-e$. This gives integrality in the affine weight-lattice sense. The derivation
coordinate of the residual representative can be chosen integrally, and the other weights in
the orbit have integral differences in derivation degree. The strictly decreasing shifted
weights inside each Levi block select the longest-left, shortest-right representatives of
Section~\ref{subsec:affprelim}. In particular this construction allows singular stabilizers.

For the deformation of \cite[(4.1), Section 5.2]{RSVV}, put
$\det=\epsilon_1+\cdots+\epsilon_N$ and project the finite weight by
$\operatorname{pr}(\lambda)=\lambda-(\sum_i\lambda_i/N)\det$. The finite half-sums satisfy
\[
 \operatorname{pr}(0,-1,\ldots,1-N)
   =((N-1)/2,(N-3)/2,\ldots,(1-N)/2).
\]
The finite and central changes of the affine standard on our ray are respectively
$uD(\epsilon_1+\cdots+\epsilon_M)$ and $uC$, with actual central scalar $c(u)=\kappa(u)-N$. On
the derived affine Cartan the direction is
\[
 \eta=C\omega_0+
 D\left(\sum_{i=1}^{M}\epsilon_i-\frac{M}{N}\det\right)
 =(C-D)\omega_0+D\omega_M,
 \tag{6.6}\label{eq:actualeta}
\]
where $\omega_i$ are affine fundamental weights with zero derivation coordinate. The pairings
are $C-D$ at node $0$, $D$ at node $M$, and zero on $J$. Thus this is precisely a direction of
\eqref{eq:eta}.

The affine derivation convention of \cite[Section 5.2.2]{RSVV} uses
$z_\lambda=-\langle\lambda,2\rho_{\rm gl}+\lambda\rangle/(2\kappa)$. At fixed trace the
squared norm of $\lambda+\rho_{\rm gl}$ differs from the squared norm of
$\operatorname{pr}(\lambda)+\rho_{\rm sl}$ by the constant squared trace divided by $N$. In a
residual dot orbit the shifted affine quadratic form is invariant, so changing the residual
highest derivation coordinate changes all of that orbit by one additive constant. On each
deformed standard the difference from the linear direction \eqref{eq:actualeta} is a scalar
series times the null root. Shifting the derivation by this scalar on both sides of the
canonical map leaves all loop actions and the map unchanged (one may also forget the
derivation as in \cite[Remark 5.2]{RSVV}). Thus the valuation filtration is unaffected.

There are two additional integral comparisons. First, the contragredient involutions in
\cite[Section 5.3.2]{RSVV} and \cite[Section 2.3]{Shan} differ on a loop mode $X^{(j)}$ by
$(-1)^j$. They send it to $(-1)^j(X^{\mathsf T})^{(-j)}$ and $(X^{\mathsf T})^{(-j)}$,
respectively, with the central element fixed. On the weight space of derivation eigenvalue
$E_0+a$ relative to the top value $E_0$, put $P=(-1)^a$. The commutator of the derivation with
$X^{(j)}$ gives $PX^{(j)}P^{-1}=(-1)^jX^{(j)}$. On restricted duals $f\mapsto f\circ P$
intertwines the two actions, is integral, and fixes the top line. It identifies their
normalized maps, including all valuation subspaces. Polynomial loop modules with upper-bounded
energy extend to the smooth Laurent-series setting because sufficiently high positive modes
annihilate each vector and a series has only finitely many negative terms. This does not
change the pairing.

Second, the trace direction of the affine $\mathfrak{gl}_N$ realization is a commuting
Heisenberg oscillator factor. Write $I$ for the identity matrix and put $a_j=I^{(j)}$,
$b_j=I^{(-j)}$, and $c_j=[a_j,b_j]$ for $j>0$. The invariant loop cocycle has zero cross terms
between the trace and derived summands because invariance forces the pairing of $I$ with
$[\mathfrak{sl}_N,\mathfrak{sl}_N]$ to be zero. Distinct positive oscillator modes commute
with one another and with the negative modes of different indices. The only condition on the
trace cocycle used below is that every $c_j$ be a unit. This can be checked using the Sugawara
convention in \cite[Section 5.2.1]{RSVV}. Splitting the quadratic expression there into trace
and trace-zero summands gives the trace contribution to $\mathcal L_0$ as
\[
 \frac{(I^{(0)})^2}{2N\kappa}
       +\frac{1}{N\kappa}\sum_{r>0} b_r a_r .
\]
The remaining terms commute with $b_j$. Comparing the commutator of this expression with $b_j$
to the relation $[\mathcal L_0,b_j]=j b_j$ in that section yields $c_j/(N\kappa)=j$ (one can
apply the identity to a highest vector in a PBW standard, where $b_j$ acts nontrivially on a
free weight lattice). In particular $c_j$ is a unit since $\kappa(0)=-e\ne0$. This argument
avoids identifying the trace cocycle with the restriction of a particular normalization of the
derived cocycle, or confusing the shifted parameter $\kappa$ with the actual derived central
scalar $\kappa-N$. The oscillator vacuum projection on a module bounded above in energy is the
locally finite sum
\[
 P_j=\sum_{r\geq0}(-1)^r b_j^ra_j^r/(r!c_j^r).
\]
Commuting $a_j$ through the powers of $b_j$ shows that $a_jP_j=0$ and $P_j$ is the identity on
$\ker a_j$, hence is idempotent. The finite Taylor identity
\[
 v=\sum_{r\ge0}\frac{b_j^r P_j a_j^r v}{r!c_j^r}
\]
follows by substitution of the formula for $P_j$ and the binomial identity. Distinct modes
commute, and for a given weight vector only finitely many positive modes or products of them
can act nontrivially, by the upper bound on the energy. Applying the Taylor identities for
those modes gives the surjective multiplication map from the polynomial Fock factor tensored
with the joint vacuum. Applying positive-mode monomials followed by the vacuum projections
extracts the coefficients of any finite polynomial expression, with unit factorials and powers
of the $c_j$. This proves injectivity. Both the Taylor expansion and coefficient extraction
preserve any invariant submodule. Since the trace modes commute with the derived affine
action, submodules in the residue category correspond to submodules of the joint vacuum. On
standard lattices PBW gives the same factorization. The trace contravariant form is orthogonal
on distinct oscillator monomials and has Gram entries $\prod_j (a_j'!)c_j^{a_j'}$ up to unit
signs on the monomials $\prod_j b_j^{a_j'}$. Thus the full canonical pairing is the derived
canonical pairing tensored with a perfect form, after unit normalization on the highest line.
In every fixed weight space this is a finite direct sum of unit multiples of derived
weight-space pairings. Its elementary exponents repeat the derived exponents with the
multiplicities of the oscillator monomials. Consequently $J^i$ of the full standard is the
oscillator polynomial factor tensored with $J^i$ of the joint vacuum, for each $i$. By the
submodule correspondence, the composition multiplicities of these layers are preserved. This
identifies the relative geometric filtration of the derived affine algebra with the actual
standard filtration of the affine $\mathfrak{gl}_N$ model. The trace and energy conventions
introduce no shift.

The ambient standard and its restricted dual are the standard and costandard of the finite
degree category by the lower-ideal property and \cite[Section 5.5]{RSVV}. Their ambient
canonical map is nonzero on the highest line modulo the maximal ideal, hence generates the
rank-one Hom in this category.
The equivalence of highest weight $R$-categories preserves the
Jantzen filtration by \cite[Proposition~1.8(b)]{Shan}.
The radical and Jantzen subobjects remain in the residue Serre ideal. We conclude from
Theorem~\ref{thm:Jrad} that the right side of \eqref{eq:reduced} equals the normalized affine
graded decomposition polynomial $D_{\lambda^\star,\mu^\star}(z)$.

\section{Direct comparison with the Fock-space canonical basis}\label{sec:graded}

\subsection{Antispherical inversion and finite wedges}

\begin{lemma}[Antispherical quotient]\label{lem:anti}
For shortest left $W_I$-coset representatives $r,s$,
\[
 n^I_{r,s}(-z)=\sum_{a\in W_I}z^{\ell(a)}h_{ar,s}(-z).
 \tag{7.1}\label{eq:anti}
\]
\end{lemma}
\begin{proof}
Use the antispherical projection in \cite[Appendix~A, p.~11 of arXiv v2]{Gruber},
which cites the proof of \cite[Proposition~3.4]{Soergel}.
Taking the coefficient of $N_r$ and using
$H_{ar}\mapsto(-z)^{\ell(a)}N_r$, then replacing $z$ by $-z$,
gives \eqref{eq:anti}.
\end{proof}

Use the degree-$n$ affine labels $\gamma,\delta$ of Section~\ref{subsec:affprelim} and write
$x_\gamma,x_\delta$ for the representatives in $X^J_I$ of a fixed residual block. In the
matrix convention with standards as rows and simples as columns, \eqref{eq:gruber} gives
\[
 (D^{-1})_{\gamma,\delta}(z)
     =n^I_{x_\delta^{-1},x_\gamma^{-1}}(-z).
 \tag{7.2}\label{eq:Dinv}
\]
The inverse can be calculated on a finite lower Bruhat truncation containing the two labels.
Indeed, write $D=1+N$, with $N$ strictly triangular, and expand $D^{-1}$ as a finite
alternating sum of powers of $N$. A nonzero product contributing to an inverse entry follows a
chain of nonzero off-diagonal decomposition entries. Starting at a fixed-size polynomial
label, every next label in such a chain is a composition factor of the preceding standard. The
Serre lower-ideal property of \cite[Lemma 5.15]{RSVV} ensures that these labels are again
fixed-size polynomial labels. Consequently the restricted inverse is the inverse of the
restricted decomposition matrix. Only labels reached by chains of standard composition factors
enter the finite calculation.

We use the finite-wedge notation $\widehat W,a(\mathbf k),W_a,\zeta(\mathbf k),r_{\mathbf k}$
of Section~\ref{subsec:klprelim}.

In Uglov's convention $(T_s-q_U^{-1})(T_s+q_U)=0$, the negative KL coefficients $\mathcal
P^-_{b,c}(q_U)$ satisfy
\[
 \mathcal P^-_{b,c}(z^{-1})=h_{b,c}(-z).
 \tag{7.3}\label{eq:negative}
\]
Indeed, putting $d=\ell(c)-\ell(b)$ in the negative coefficient formula recalled in
Section~\ref{subsec:klprelim} gives $(-z)^dP_{b,c}(z^{-2})=h_{b,c}(-z)$ after substitution. By
the finite-wedge formula recalled there and \eqref{eq:anti},
\[
 \begin{aligned}
 \Delta^{-,U}_{\mathbf k,\mathbf l}(z^{-1})
 &=\sum_{a'\in W_a}z^{\ell(a')}
       \mathcal P^-_{a'r_{\mathbf l},r_{\mathbf k}}(z^{-1})\\
 &= n^{W_a}_{r_{\mathbf l},r_{\mathbf k}}(-z).
 \end{aligned}
 \tag{7.4}\label{eq:wedge}
\]
The formula requires the same residue and ordered-block vectors for the two wedges. Otherwise
the coefficients vanish between those sectors.

\subsection{Ordered beta numbers and length-zero transport}

We now match the indices in \eqref{eq:Dinv} and \eqref{eq:wedge}. Write $\mathsf R$ for
reversal of the two components and $\mathsf T$ for componentwise transpose, so
$\gamma^\star=\mathsf R\mathsf T\gamma$. For charge vectors $\mathsf R$ again denotes reversal
and $s^\star=-\mathsf R s$.

In the residue affine weight of $\gamma$ use the entries
\[
 b_{p,i}=\gamma_i^{(p)}+\nu_p+1-i
      \qquad(1\leq p\leq2,\ 1\leq i\leq\nu_p).
 \tag{7.5}\label{eq:beads}
\]
List the blocks by increasing $p$ and the entries in each block by increasing $i$. The numbers
$b_{p,i}$ then decrease strictly within each block. Write each $b_{p,i}=c+eb$ with $1\leq
c\leq e$. Assign the component $d=3-p$ in the original Uglov wedge and form the bead
\[
 k=c+e(d-1)+2eb.
 \tag{7.6}\label{eq:wedgebead}
\]
Sort these beads in decreasing order, obtaining $\mathbf k(\gamma)$. Grouping them by
decreasing $d$ and then decreasing $c+eb$ recovers the tuple \eqref{eq:beads}, exactly the
permutation used in \cite[Proposition~3.20]{Uglov}. In particular the original Uglov finite
wedge label and charge are $\mathsf R\gamma$ and $\mathsf R\nu$. This agrees with the ordering
in \cite[Appendix~A.4.2, (A.7), arXiv v2]{VV}.

The sum of the entries \eqref{eq:beads} is
\[
 S=n+\sum_{p=1}^{2}\nu_p(\nu_p+1)/2,
\]
independent of the label. The affine linkage criterion uses both this trace and the residue
multiset of the beads \cite[Claim 5.13]{RSVV}. At fixed size these blocks are exactly the Fock
weight blocks. Indeed let $n_i(\gamma)$ count the boxes of residue $i\in\ZZ/e\ZZ$ at charge
$\nu$ in the increasing block order. Adding a box of residue $i$ replaces a bead of residue
$i$ by one of residue $i+1$, by \eqref{eq:beads}. The number of beads of residue $i$ is
therefore its vacuum value plus $n_{i-1}(\gamma)-n_i(\gamma)$. If two bead residue multisets
at size $n$ agree, the differences of their node counts are constant around the residue cycle.
Their sum is zero, so all differences vanish. The converse follows from the same formula.
Simultaneously reversing components and charge preserves these counts. It is thus legitimate
to invert the Fock transition matrix on the same affine blocks. Fix such a block and let $a$
be the nondecreasing list of its bead residues in $\{1,\ldots,e\}$. Let $\pi$ be the
length-zero element of $\widehat W$ with
\[
 (a_1,\ldots,a_N)\cdot\pi=(a_2,\ldots,a_N,a_1+e).
\]
Set $k=(S-\sum_i a_i)/e$ and $a^0=a\cdot\pi^k$.

\begin{lemma}[Fixed-trace transport]\label{lem:pi}
The vector $a^0$ is in the closed antidominant alcove at shifted level $-e$, with sum $S$. Its
stabilizer in $W_{\rm aff}$ is $\pi^{-k}W_a\pi^k$. For all the relevant labels one can write
$r_{\mathbf k(\gamma)}=\pi^k v_\gamma$ with $v_\gamma\in W_{\rm aff}$. Then
$x_\gamma=v_\gamma^{-1}$ is the affine representative above, and the antispherical
coefficients in \eqref{eq:wedge} transport to the ordinary affine coefficients in
\eqref{eq:Dinv} without a degree factor.
\end{lemma}
\begin{proof}
The rotation $\pi$ and its inverse preserve the conditions of being nondecreasing and having
spread at most $e$. The sum changes by $e$ at each rotation. These give the asserted alcove
and trace conditions. Conjugation gives the stabilizer and is a permutation of the affine
simple reflections. The extended degree homomorphism is exactly the sum difference divided by
$e$, with kernel $W_{\rm aff}$, so each representative has the asserted factorization.
Inversion of the right action converts translations by $+e$ times a vector to the left action
by $-e$ times that vector, the negative-level affine dot action on shifted finite weights.
Thus $x_\gamma$ takes $a^0$ to the desired tuple. The longest-right condition for $r_{\mathbf
k(\gamma)}$ with respect to the Levi follows from strict decrease of each block
\cite[Proposition~3.8]{Uglov}. The shortest-left condition holds by definition. Transport and
inversion yield longest-left $W_J$ and shortest-right $W_{a^0}$, as required.

The extended Hecke algebra has $H_{\pi^kv}=H_{\pi^k}H_v$, with the bar fixing the length-zero
factor. The triangular characterization, or the explicit coefficient formula in \cite[Section
3.2]{Uglov}, identifies the KL coefficients of $\pi^k v,\pi^k v'$ with those of $v,v'$. For
$b\in W_a$ one has
$b r_{\mathbf k(\delta)}=\pi^k(\pi^{-k}b\pi^k)v_\delta$,
and the conjugate has the same length. Substitution in \eqref{eq:wedge} gives the asserted
coefficient transport.
\end{proof}

\begin{example}
For $e=3$, $a=(1,1,2,3)$ and $S=13$, one has $k=2$ and
\[
 a^0=(2,3,4,4).
\]
The spread is $2$, and the finite stabilizer interchanging the first equal entries of $a$ is
transported to the stabilizer interchanging the last equal entries of $a^0$. The length-zero
transport thus changes the standard stabilizer but contributes no power of $z$.
\end{example}

\subsection{Passage to semi-infinite wedges and the BJ convention}
Take $M$ sufficiently large with $e\mid M$, as in Section~\ref{sec:labels}. All retained
entries of \eqref{eq:beads} are positive, while the entries omitted from the infinite tail are
nonpositive (the omitted partition parts are zero). In \eqref{eq:wedgebead} the retained beads
are then positive and the omitted beads nonpositive. Thus $\mathbf k(\gamma)$ consists exactly
of the first $N$ beads of the semi-infinite wedge. Increasing both components of $\nu$ by $e$
shifts every bead of the entire semi-infinite sequence by $2e$ and shifts the total charge by
$2e$. The ordinary partition $\Lambda_\gamma$ of that sequence, obtained by subtracting its
charged vacuum sequence, is unchanged. The finite family of sizes $|\Lambda_\gamma|$ is
therefore bounded independently of this common increase of $M$. Choose $M$ with $N$ exceeding
their maximum as well as satisfying the separate bounds $\nu_p\geq n$. The stabilization in
\cite[\S4.4, Lemma~4.10 and the paragraph after (40)]{Uglov} now applies simultaneously to the
entire coefficient matrix at the chosen labels. Its bound uses the ordinary wedge degree
$|\Lambda_\gamma|$. This gives equality of the corresponding finite and semi-infinite
canonical coefficients without a degree shift.

Since $\nu_p\geq n$, all bipartitions of size $n$ occur. The residue-count argument and
homogeneity of the semi-infinite canonical bases show that \eqref{eq:Dinv}--\eqref{eq:wedge}
compare all entries in the corresponding finite block matrices. Both sides vanish across
distinct residue blocks. The closure-under-composition-factors argument preceding
\eqref{eq:negative} identifies the restricted affine inverse with the inverse on this entire
finite set. Combining Lemma~\ref{lem:pi} with these formulas gives
\[
 (D^{-1})_{\gamma,\delta}(z)
 =\Delta^{-,U}_{\mathsf R\gamma,\mathsf R\delta}
          (\mathsf R\nu;z^{-1}).
 \tag{7.7}\label{eq:matrixminus}
\]
Uglov's inverse-transpose identity of Section~\ref{subsec:klprelim} now gives
\[
 D_{\gamma,\delta}(z)=
 \Delta^{+,U}_{\mathsf T\delta,\mathsf T\gamma}(-\nu;z).
 \tag{7.8}\label{eq:matrixplus}
\]
To make the inversion explicit, put $s'=-\nu$ and define matrices indexed by the same affine labels by
\[
 A_{\gamma,\delta}=\Delta^{+,U}_{\mathsf T\gamma,\mathsf T\delta}(s';z),
 \qquad
 B_{\gamma,\delta}=\Delta^{-,U}_{\mathsf R\gamma,\mathsf R\delta}(\mathsf R\nu;z^{-1}).
\]
Since $(\mathsf T\gamma)^\star=\mathsf R\gamma$ and $(s')^\star=\mathsf R\nu$, Uglov's
inversion formula \cite[Theorem~5.15]{Uglov} gives $BA^{\mathsf t}=1$ after relabelling the
intermediate standard vectors. The finite blocks here include all labels, so the sum in the
identity is unrestricted within each weight block. By \eqref{eq:matrixminus}, $B=D^{-1}$,
whence $D=A^{\mathsf t}$. This proves \eqref{eq:matrixplus}. The transposition is essential
because a decomposition row is a standard label, while a row of $A$ is a canonical-vector label.

\begin{lemma}[Change of node order]\label{lem:bar}
For a surviving vacuum canonical label $\mu$ in the BJ Fock convention,
\[
 d_{\lambda,\mu}^{s}(z)=
 \Delta^{+,U}_{\mathsf R\mu,\mathsf R\lambda}(\mathsf R s;z).
 \tag{7.9}\label{eq:rev}
\]
A simultaneous charge shift by a multiple of $e$ leaves these vacuum coefficients unchanged.
\end{lemma}
\begin{proof}
Compare \cite[Section 2.1 and Remark 2.2]{Uglov} with \cite[Section 2.1]{Jacon}. The latter is
the order used in \cite[Example 5.5]{BJ}. Reversing both the multipartition components and the
charge preserves contents and residues, and converts decreasing component tie-break into
increasing component tie-break. A simultaneous shift by $e$ preserves the comparisons and
residues as well. In either case the corresponding permutation of standard vectors intertwines
the node-count formulas for the Chevalley generators and carries vacuum to vacuum. The two
bars agree on the vacuum-generated module, since they fix the vacuum and commute with the
lowering operators \cite[Proposition~4.12]{Uglov}. The canonical vector of a vacuum label is
characterized by bar invariance and congruence to the leading standard vector modulo $z$ times
the polynomial lattice. For completeness the uniqueness comparison does not require an a
priori identification of all bars on the reducible Fock space. Transport the vacuum canonical
vector and compare it with the target canonical vector. Their difference is bar invariant and
lies in $z$ times the target polynomial lattice. At a maximal label in its finite triangular
support its coefficient must satisfy $a(z)=a(z^{-1})$ with $a(z)\in z\ZZ[z]$, so it is zero.
This proves the equality and the charge-shift assertion.
\end{proof}

\begin{example}
For equal charges $s=(0,0)$, the two possible one-box vectors illustrate the convention. In BJ order
\[
 f_0|\varnothing,s\rangle
 =|((1),\varnothing),s\rangle
  +z|(\varnothing,(1)),s\rangle.
\]
In Uglov's original order the coefficient $z$ belongs to $((1),\varnothing)$. Reversing the
labels and charges identifies the expressions, as in Lemma~\ref{lem:bar}. This example also
explains the order of the two indices in \eqref{eq:rev}.
\end{example}

For the graded canonical-basis comparison, see
\cite[Theorem~5.23 and Corollary~5.24, published version]{Webster}.
The calculation above tracks the labels, the charge and the
grading variable in the Bonnaf\'e--Jacon conventions.
For the comparison at $z=1$, see \cite[(7.2)]{RSVV}.
\begin{theorem}[The labelled affine decomposition polynomial]\label{thm:fock}
Under the affine label dictionary in \eqref{eq:functor}, for every $\lambda\in\Bip(n)$ and
every $\mu\in\Bip_e^s(n)$,
\[
 D_{\lambda^\star,\mu^\star}(z)=d^s_{\lambda,\mu}(z).
 \tag{7.10}\label{eq:gradedtarget}
\]
\end{theorem}
\begin{proof}
In \eqref{eq:matrixplus} put $\gamma=\lambda^\star$ and $\delta=\mu^\star$. Then $\mathsf
T\gamma=\mathsf R\lambda$ and $\mathsf T\delta=\mathsf R\mu$. Since $\nu=(M,M-m)$ with $M\in
e\ZZ$, the charge $-\nu=(-M,m-M)$ differs from $\mathsf R s=(0,m)$ by a simultaneous shift of
$-M$. Lemma~\ref{lem:bar} proves \eqref{eq:gradedtarget}. All comparisons in
\eqref{eq:matrixminus}--\eqref{eq:rev} are polynomial equalities, so they determine the
grading as well as the character.
\end{proof}

\section{The radial formula and its deformation}\label{sec:mainproof}

First identify the residue labels in the cellular and Fock realizations. Property (B) of the
cellular input from \cite[Theorem~6.9]{ZhangSemicont} supplies the unitriangular cellular
decomposition matrix for $\unlhd_r$. In each surviving column the unique maximal label is its
label and the corresponding entry is one. Property (B$'$) and Lemma~\ref{lem:labels} identify
its rows with the generic irreducibles. Because $m\leq r<m+e$, Ariki's theorem and the
canonical triangularity recalled in Section~\ref{subsec:klprelim} identify the same columns
with those labelled by $\Bip_e^s(n)$, with unique maximal label in each column and coefficient
one. Thus these labels are equal and the surviving cellular simple $D(\mu)$ is the simple
indexed by $\mu$ in the charge-$s$ realization. This uses the unitriangularity argument of
\cite[Theorem~4.5]{BJ} with the stated cellular datum and generic labels.

We can now compare the layers, including degree zero. The
three equalities below follow from Theorem~\ref{thm:reduction},
Theorem~\ref{thm:Jrad} with its affine label convention, and
Theorem~\ref{thm:fock}, respectively.
\[
 \begin{aligned}
 \sum_{i\geq0}[J^iS(\lambda)/J^{i+1}S(\lambda):D(\mu)]z^i
 &=\sum_{i\geq0}
 [J^i\Delta_{\Aa}(\lambda^\star)/J^{i+1}\Delta_{\Aa}(\lambda^\star):
 L_\Aa(\mu^\star)]z^i\\
 &=D_{\lambda^\star,\mu^\star}(z)\\
 &=d^s_{\lambda,\mu}(z).
 \end{aligned}
\]
This proves the polynomial identity of
Theorem~\ref{thm:intro}(2) over $\CC$. The common order uses
$\alpha$, while the direction in \eqref{eq:actualeta} uses the
slope $\theta$. Both satisfy the inequalities required for
their respective comparisons. Theorem~\ref{thm:transfer}
fixes the unit normalization of the original form.
By Theorem~\ref{thm:Jrad} each affine layer is semisimple.
The exact corner functor carries it to the corresponding cellular
layer and takes each simple to a simple or zero. This proves
semisimplicity over $\CC$ as well.

\begin{corollary}[Residue-field independence in characteristic zero]\label{cor:field}
Let $k$ be any field of characteristic zero, and let $q_0,Q_0\in k^\times$ satisfy that
$\zeta_0=q_0^2$ is a primitive $e$th root of unity, $e\geq2$, and $-Q_0^2=\zeta_0^m$. Fix the
same universal cellular datum and any allowed rational $\theta$ with $m<\theta<m+e$. For the
radial specialization
\[
 q_B\longmapsto q_0(1+t)^{1/2},\qquad
 Q_B\longmapsto Q_0(1+t)^{\theta/2}
 \quad\text{over } k[[t]],
\]
the nonzero cellular simples are indexed by $\Bip_e^s(n)$ and the layers are semisimple and
the graded multiplicity formula
\eqref{eq:target} holds over $k$.
\end{corollary}
\begin{proof}
Both parameters are roots of unity. The subfield $F=\QQ(q_0,Q_0)\subset k$ is a number field.
All radial Gram matrices and action matrices in the original cellular bases have coefficients
in $F[[t]]$, since the exponents are rational and the universal coefficients are Laurent
polynomials over $\ZZ$. Choose an embedding $F\hookrightarrow\CC$ sending $\zeta_0$ to
$\exp(2\pi\mathrm{i}/e)$. Such an embedding exists by the Galois description of the cyclotomic
subfield $\QQ(\zeta_0)$ and the extension of embeddings of number fields. Under this embedding
the specialization is exactly \eqref{eq:radial}, with an allowed choice of the two square-root
constants.

For each embedding $F\to k$ or $F\to\CC$, the induced power-series ring map is flat and sends
$t$ to $t$. Thus the valuation filtration on each cell lattice commutes with the corresponding
extension of residue scalars, by Smith normal form.
By \cite[Theorem~3.4]{GL}, the nonzero quotients of the cell
modules over $F$ by the radicals of their forms are absolutely simple.
Taking the radical of the form commutes with scalar extension, so the surviving labels do not
change. Extending a composition series consequently preserves each labelled multiplicity. The
complex equality already proved gives the same equality over $F$ and then over $k$, with
unchanged charge $(m,0)$.
Semisimplicity of a layer descends from $\CC$ to $F$.
The scalar extension of the radical of the finite-dimensional
$F$-algebra is a nilpotent ideal, so it annihilates every
semisimple complex layer. Faithful scalar extension shows that
the radical already acts by zero over $F$. Absolute simplicity
of the constituents then preserves semisimplicity over $k$.
\end{proof}

\begin{remark}
For a fixed residue charge, the multiplicity polynomials
are independent of the rational slope in the charge interval.
Changing the order on the universal exponent group within a
fixed chamber gives isomorphic filtered modules at a common
specialization by Corollary~\ref{cor:refinement}. In
Section~\ref{subsec:valuation} we will compare subspaces in a
fixed residual basis along curves with a common direction.
\end{remark}

For the type $A$ derivative test see \cite[\S9]{LLT}.
For related derivative and Jantzen sum identities, compare
\cite[Corollary~2.7 and Theorem~2.8]{Yvonne} for cyclotomic
$v$-Schur algebras and \cite[Lemma~4.1, Theorem~4.14 and Corollary~4.15]{Mathas}
for cyclotomic Hecke algebras. Here we also recover every elementary
exponent of the specified cellular Gram matrix.
\begin{corollary}\label{cor:gram}
Under the hypotheses of Theorem~\ref{thm:intro}(2), every Jantzen layer of $S(\lambda)$ is
semisimple. If $t^{a_1},\ldots,t^{a_d}$ are the Smith diagonal entries, up to units, of the
original cellular Gram matrix $G_\lambda$ over $R$, then
\[
 \sum_{j=1}^d z^{a_j}
   =\sum_{\mu\in\Bip_e^s(n)}\dim_kD(\mu)\,
           d^s_{\lambda,\mu}(z),
\]
and in particular
\[
 \operatorname{ord}_t\det G_\lambda
   =\sum_{\mu\in\Bip_e^s(n)}\dim_kD(\mu)\,
              (d^s_{\lambda,\mu})'(1).
\]
In the Grothendieck group of the specialized cellular algebra the corresponding sum formula is
\[
 \sum_{i\geq1}[J^i S(\lambda)]
    =\sum_{\mu\in\Bip_e^s(n)}(d^s_{\lambda,\mu})'(1)[D(\mu)].
\]
\end{corollary}
\begin{proof}
Semisimplicity follows from Corollary~\ref{cor:field}. In a Smith basis the $i$th layer of the
filtration has dimension equal to the number of exponents $a_j=i$. Taking dimensions of the
main formula gives the polynomial identity. Differentiating at $z=1$ and using
$\operatorname{ord}_t\det G_\lambda=\sum_j a_j$ gives the determinant identity. For the sum
formula, each layer $J^j/J^{j+1}$ occurs in the class of $J^i$ precisely for $1\leq i\leq j$,
so its coefficient is multiplied by $j$ in the sum. This gives the derivative formula in the
Grothendieck group. Semisimplicity of the cellular layers alone is not an assertion that their
filtration is the radical filtration of the cell module.
\end{proof}

\roomfor{11}
\begin{example}[The first nonsemisimple radial case]
\label{ex:rankone}
Take $n=1$, $m=0$, and $0<\theta<1$. Put $\lambda_+=((1),\varnothing)$ and
$\lambda_-=(\varnothing,(1))$. The lower ideal is generated by $c=Q_B-T_t$ with form
$(1-\rho)/Q_B$, and $\rho(0)=1$. The corresponding cell lattice $S_R(\lambda_-)$ has
elementary exponent one, while the upper cell has form one. At the residue the two generic
characters coincide, and only $D(\lambda_+)$ survives. With columns indexed by surviving
labels, the graded matrix is
\[
 \begin{array}{c|c}
  &D(\lambda_+)\\\hline
 S(\lambda_+)&1\\
 S(\lambda_-)&z
 \end{array}.
\]
This is exactly the coefficient column of the vacuum vector $f_0|\varnothing,(0,0)\rangle$ in
the BJ convention. For a different specialization with $\rho(0)\ne1$, both cell pairings are
units and there is no positive-degree Jantzen layer.
\end{example}

\begin{example}[The rank-two decomposition matrix at equal charges]
Let $n=2$, $e\geq3$, $s=(0,0)$ and $0<\theta<1$. There are five standard labels. Put
\[
 A=((2),\varnothing),\quad B=((1,1),\varnothing),\quad
 C=((1),(1)),\quad A'= (\varnothing,(2)),\quad
 B'=(\varnothing,(1,1)).
\]
The one-box formula of Section~\ref{sec:graded} and the node-addition rule yield
\[
 \begin{aligned}
 f_1f_0|\varnothing,s\rangle&=|A,s\rangle+z|A',s\rangle,\\
 f_{e-1}f_0|\varnothing,s\rangle&=|B,s\rangle+z|B',s\rangle,\\
 f_0^{(2)}|\varnothing,s\rangle&=|C,s\rangle.
 \end{aligned}
\]
For the last identity the two possible paths of adding nodes of residue zero give the
coefficients $z$ and $z^{-1}$ before division by $[2]_z=z+z^{-1}$. Since $e\geq3$, the
residues $0,1,e-1$ are distinct, and the three displayed vectors lie in distinct weights. Each
is bar invariant and has the required canonical leading term. They are the entire size-two
vacuum canonical basis because the first lowering operator must be $f_0$, and the only
possible second residues are $0,1,e-1$.

Theorem~\ref{thm:intro}(2) gives the graded Jantzen matrix
\[
\begin{array}{c|ccc}
 &D(A)&D(B)&D(C)\\ \hline
 S(A)&1&0&0\\
 S(B)&0&1&0\\
 S(C)&0&0&1\\
 S(A')&z&0&0\\
 S(B')&0&z&0
\end{array}
\]
In particular $\dim D(A)=\dim D(B)=1$ and $\dim D(C)=2$ by the bitableau counts. The Smith
exponents of the original Gram matrices are $(0)$ for $A,B$, $(0,0)$ for $C$, and $(1)$ for
$A',B'$. This illustrates both the graded formula and the elementary-exponent identity of
Corollary~\ref{cor:gram}.
\end{example}

\subsection{Initial forms of the minors}\label{subsec:valuation}

A radial assignment of the two parameters can have a kernel on the
Laurent ring. It need not give a valuation of its fraction field.
At a fixed rank the finite-jet lemma
\cite[Lemma~8.6]{ZhangEarlier} suffices. If $G$ is generically
invertible over $F[[t]]$ and every elementary exponent is less
than $B$, then every matrix congruent to $G$ modulo $t^B$
gives the same residual filtration in the given coordinates.
In \cite[Theorem~8.8]{ZhangEarlier} the bound $B$ was chosen
for the finitely many Gram matrices of a fixed rank.
To choose the perturbation independently of the rank, we use the whole interval
of slopes in Theorem~\ref{thm:intro}(2).

\begin{lemma}[Initial forms and the residual filtration]\label{lem:minors}
Let $G$ be a square matrix of size $N$ over $F[[x,y]]$ with
nonzero determinant. For $1\le j\le N$ set
\[
 b_j=\ord_{\mathfrak m}I_j(G),\qquad b_0=0,\qquad
 H_j=(\textstyle\bigwedge^j G)_{b_j},
\]
where the subscript denotes the homogeneous component of degree
$b_j$ entry by entry. Let $\gamma$ be an arc of order $h$ and
direction $[1:\theta]$ as in Section~\ref{subsec:dvr}.
Suppose $H_j(1,\theta)\ne0$ for all $j$.
Then $G_\gamma$ is generically invertible and its elementary
exponents, in increasing order, are $h(b_j-b_{j-1})$. If
$\ell_\theta$ is the line $(x,y)=(t,\theta t)$, the filtrations
in the common residual source $F^N$ satisfy
\begin{equation*}\tag{8.1}\label{eq:curveflag}
 J^i_\gamma=J^{\lceil i/h\rceil}_{\ell_\theta}
 \qquad (i\ge0).
\end{equation*}
\end{lemma}
\begin{proof}
Substitution in the exterior power gives
\[
 \bigwedge^j G_\gamma=
   c^{b_j}t^{hb_j}H_j(1,\theta)+O(t^{hb_j+1}).
\]
For $j=N$ this gives generic invertibility. For each $j$ the
sum of the $j$ smallest elementary exponents is $hb_j$ by the
determinantal ideal formula of Section~\ref{subsec:dvr}.
Subtraction gives the assertion about exponents.

Write the exponents on the line as $a_1\le\cdots\le a_N$.
If $a_j<a_{j+1}$, define the subspace
\[
 U_j=\{v:H_j(1,\theta)(v\wedge v_2\wedge\cdots\wedge v_j)=0
                 \text{ for all }v_2,\ldots,v_j\in F^N\}.
\]
In Smith bases the coefficient of least degree in the exterior
power has a single nonzero diagonal entry, with index set
$\{1,\ldots,j\}$. Indeed every other set uses a larger exponent.
Its contraction kernel is the span of the remaining source
vectors. Passing back to the given bases uses just the reductions
of the two invertible change-of-basis matrices. Thus $U_j$ is
the image in the residual source of the Smith summands with
indices greater than $j$. The arc gives the same kernel, since
its leading coefficient differs by the scalar $c^{b_j}$.
All nonzero proper filtration terms arise at such gaps.
The full and zero subspaces account for the remaining cases,
including a single repeated exponent. This proves \eqref{eq:curveflag}.
\end{proof}

\roomfor{12}
\begin{example}[A residual subspace in fixed coordinates]\label{ex:minors}
Take
\[
 G(x,y)=
 \begin{pmatrix}1&x\\ x&y\end{pmatrix},
 \qquad b_1=0,\quad b_2=1,\quad
 H_1=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad H_2=y .
\]
For $x=t^h$ and $y=\theta t^h+t^{h+1}$ with $\theta\ne0$,
the exponents are $0,h$. The residual kernel is $F(0,1)$
in degrees $1,\ldots,h$ and zero thereafter. The lift
$(-x,1)^{\mathsf T}$ pairs by the column $(0,y-x^2)^{\mathsf T}$.
On $x=t,\ y=0$, the determinant has order two and this
subspace persists to degree two. The vanishing of $H_2(1,0)$
detects the change.
\end{example}

\begin{theorem}[Arcs with a prescribed direction]\label{thm:arcs}
Use the universal datum of Theorem~\ref{thm:intro}(2) and
the constants of Corollary~\ref{cor:field} in a characteristic-zero
field $F$. In the formal coordinates
\begin{equation*}\tag{8.2}\label{eq:xy}
 x=\log(q/\zeta_0),\qquad
 y=\log(\rho/\zeta_0^m),\qquad
 \zeta_0=q_0^2,\qquad -Q_0^2=\zeta_0^m,
\end{equation*}
let $\gamma$ be any arc of order $h\ge1$ with direction $[1:\theta]$
for a rational $\theta$ in $(m,m+e)$. For every rank $n$ and
every cell the equality \eqref{eq:curveflag} holds in the given
residual cellular basis. The nonzero layers are semisimple and the
matrix of multiplicity polynomials has entries $d^s_{\lambda\mu}(z^h)$.
\end{theorem}
\begin{proof}
The coordinates in \eqref{eq:xy} amount to setting
$q_B=q_0\exp(x/2)$ and $Q_B=Q_0\exp(y/2)$. Thus the same
universal Gram matrix $G_\lambda$ over $F[[x,y]]$ can be used
for all lines, with the same residual action. Its determinant is
nonzero since it is nonzero on a radial line. The line
$y=\sigma x$ is the radial map of slope $\sigma$ after the
unramified change of variable $t_{\rm rad}=\exp(x)-1$.
For every $\sigma\in\QQ\cap(m,m+e)$,
Corollaries~\ref{cor:field} and~\ref{cor:gram} give the same
elementary exponents on this line.

Fix $j$. At least one entry of $H_j(1,T)$ is a nonzero
polynomial in $T$, since $H_j$ is a nonzero homogeneous matrix.
There is consequently a rational slope in the interval on which
the order of $I_j(G_\lambda)$ equals $b_j$. This order is the
sum of the $j$ smallest exponents, so every rational slope in
the interval attains it. In particular $H_j(1,\theta)\ne0$.
This argument applies separately to every $j$, every cell and every
rank with the same prescribed $\theta$.

Lemma~\ref{lem:minors} now gives \eqref{eq:curveflag}. These
subspaces are submodules for the same specialized algebra. A
layer at index $i$ on the line appears at index $hi$ on the
arc, and all indices between successive multiples of $h$ have
zero layer. The claim follows from the corresponding result
on the line.
\end{proof}

For example, in the universal fraction field over $\QQ$ the assignment
\[
 q_B\longmapsto q_0(1+t)^{1/2},\qquad
 Q_B\longmapsto Q_0(1+t)^{\theta/2}\exp(t^2)
\]
works simultaneously in all ranks. Indeed the first image is
nonconstant and algebraic over $\CC(t)$, whereas the second is
transcendental over $\CC(t)$ after embedding the number field
of the constants into $\CC$. The latter assertion follows by
comparing exponential and polynomial growth on the positive
real axis. The images are therefore algebraically independent
over $\QQ$. The element $q^e-1$ has order one, so the restricted
valuation has value group $\ZZ$. Its residue field is
$\QQ(q_0,Q_0)$, and the logarithmic direction is $[1:\theta]$.
This proves the simultaneous version of \cite[Theorem~8.8]{ZhangEarlier}.
The choice of perturbation still matters, even if the order of
$q^e-1$ is fixed. We recall the following example from
\cite[Proposition~8.9]{ZhangEarlier}.

\begin{proposition}[Dependence on the choice of valuation]\label{prop:valuation-dependence}
Even among discrete valuation rings in $K_0$ with the prescribed center and value group $\ZZ$,
the filtration of \cite[Section 4.5]{BJ} need not be independent of the valuation. In rank
one, with $e=2$, $m=0$ and $r=0$, for every integer $h\geq1$ there is such a ring for which
the column of graded cellular multiplicities is $(1,z^h)^{\mathsf t}$ in the order
$(\lambda_+,\lambda_-)$ of Example~\ref{ex:rankone}.
\end{proposition}
\begin{proof}
Choose the same specialization $q_0=Q_0=\mathrm i$, where $\mathrm i^2=-1$, for every $h$. Define
\[
 q_B\longmapsto \mathrm i(1+t),\qquad
 Q_B\longmapsto \mathrm i\exp(t^h).
\]
As in the construction following Theorem~\ref{thm:arcs},
the first image is nonconstant algebraic over $\CC(t)$ and the second is transcendental over
$\CC(t)$, so this is an embedding of $K_0$ into $\QQ(\mathrm i)((t))$. Restrict the valuation
and denote its ring by $\mathscr W_h$. The element $q_B^2+1$ has value one, so the restricted
valuation already has value group $\ZZ$. The center is independent of $h$ and the residue
field is $\QQ(\mathrm i)$. In the original rank-one cellular datum, the lower-cell Gram scalar
is $Q_B+Q_B^{-1}$, and its image is
\[
 \mathrm i\bigl(\exp(t^h)-\exp(-t^h)\bigr)
     =2\mathrm i\,t^h+\text{terms of higher valuation}.
\]
Thus its value is $h$, whereas the upper-cell form is one. Both residual cell modules are
one-dimensional and isomorphic to the unique simple $D(\lambda_+)$ after scalar extension. The
claimed column follows from the definition of the filtration. The charge-$(0,0)$ canonical
column is $(1,z)^{\mathsf t}$. For $h>1$ it does not agree with the column for $\mathscr W_h$.
Indeed \eqref{eq:xy} gives $x=2\log(1+t)$ and $y=2t^h$.
For $h>1$ the slope is $0$, an endpoint of the charge interval,
although $q+1$ still has order one.
\end{proof}

\section{Valuations on the original parameter field}\label{sec:group}

We now take the ordered group and the character in the
introduction. The valuation must be defined on
$K=\operatorname{Frac}\ZZ[\Gamma]$, even when $a$ and $b$ satisfy
a relation, or $\Gamma$ has other generators. We first choose
one chamber index and one rational slope valid for every
admissible rank. We then realize that slope by an embedding
of $K$ with a specified value group. This extends the
fixed-rank comparison of \cite[Corollary~8.10]{ZhangEarlier}.

\subsection{Chamber, charge and slope}

\begin{lemma}[Compatible choice of parameters]\label{lem:choice}
Under \eqref{eq:bjcharge}, one can choose $r,\theta$ as in
\eqref{eq:choices} such that the Bonnaf\'e--Jacon order and
generic labels for the given weights are those of rank-$r$
domino insertion in every admissible rank $n$.
The assignment $a\mapsto1/2,\ b\mapsto\theta/2$ extends to
a rational linear functional on $\Gamma_\QQ=\QQ\otimes_\ZZ\Gamma$.
If $b=ja$ for an integer $j$, then $e$ is even and one may take
\[
              r=\theta=j,\qquad m=j-e/2 .
\]
\end{lemma}
\begin{proof}
The upper bound in \eqref{eq:bjcharge} makes the set of integers
$u\ge0$ with $ua\le b$ finite and nonempty. Write $r$ for its
largest member. Then $m\le r<m+e$.
If $ra<b$, the chamber is fixed by $ra<b<(r+1)a$.
For independent $a,b$ take $\theta=r+1/2$. Otherwise write
$b=\theta a$ in $\Gamma_\QQ$. Clearing a positive denominator
shows $r<\theta<r+1$. In both cases the linear assignment
respects all relations on $a,b$.

If $b=ja$, admissibility is precisely $n\le j$.
In this asymptotic range one can use any domino rank
at least $n-1$, by \cite[\S4.2 and Remarks~3.2, 3.7]{BJ}.
In particular $r=j$ works for all these $n$. The character
satisfies $\zeta^j=\chi(b)^2=-\zeta^d$. Thus $-1$ lies in the
cyclic group generated by $\zeta$, so $e$ is even and
$j-d\equiv e/2\bmod e$. The strict inequalities
$m<j<m+e$ give $m=j-e/2$. Taking $\theta=j$ respects
$b=ja$. Extend the functional from the span of the two weights
to a basis of $\Gamma_\QQ$.
\end{proof}

\begin{example}[An integral slope above the last wall]\label{ex:integer}
Take $\Gamma=\ZZ a$, $b=3a$, $e=4$ and
$\chi(a)=\exp(\pi\mathrm i/4)$. Then $\zeta=\mathrm i$, $m=1$
and the admissible ranks are $1,2,3$. We use $r=3$ throughout.
The deformation satisfies
\[
       q=\mathrm i(1+t),\qquad
       \rho=-q^3=\mathrm i(1+t)^3 .
\]
We use $\theta=3$ for the deformation and $\alpha=7/2$ for the
order comparison. In \eqref{eq:affine} one takes $C=2,D=1$,
so \eqref{eq:actualeta} gives $\omega_0+\omega_M$.

\begin{center}
\begin{tikzpicture}[x=2.42cm,y=1cm,>=stealth,font=\small]
 \draw[black!45,->] (.76,0)--(5.29,0);
 \draw[line width=1.2pt,teal!80!black] (1,0)--(5,0);
 \foreach \p in {1,5} \draw[teal!80!black,fill=white,line width=.8pt] (\p,0) circle (2.2pt);
 \draw[black!65,thick] (3,.34)--(3,.52)--(4,.52)--(4,.34);
 \node[above] at (3.5,.54) {chamber $(r,r+1)$};
 \foreach \p in {2,4} {\draw (\p,.06)--(\p,-.06); \node[below] at (\p,-.06) {$\p$};}
 \node[below] at (1,-.08) {$m=1$};
 \node[below] at (5,-.08) {$m+e=5$};
 \fill (3,0) circle (2.3pt);
 \draw (3,-.02)--(2.81,-.54);
 \node[below] at (2.81,-.53) {$\theta=r=3$};
 \draw[fill=white,line width=.9pt] (3.5,.085)--(3.555,0)--(3.5,-.085)--(3.445,0)--cycle;
 \draw (3.5,-.085)--(3.64,-.54);
 \node[below] at (3.64,-.53) {$\alpha=7/2$};
 \node[above,teal!80!black] at (1.83,.04) {charge interval};
\end{tikzpicture}
\end{center}
\noindent
The marked endpoint of the chamber lies strictly inside the
charge interval. In every integral case of Lemma~\ref{lem:choice}
the identity $\rho=-q^j$ rules out a generic collision. With
$C=2,D=1$ the cross-block differences in Section~\ref{sec:labels}
are $le+(1-2l)u$ for $l\in\ZZ$.

The effect is visible at $n=2$. Write
$A=((1,1),\varnothing)$, $B=((1),(1))$ and
$C=(\varnothing,(2))$. Suppressing the charge $(1,0)$ in
the kets and writing $|0\rangle$ for the vacuum, we have
\[
 f_0f_1|0\rangle=|A\rangle+z|B\rangle,\qquad
 f_1f_0|0\rangle=|B\rangle+z|C\rangle .
\]
The second step in each path compares two nodes of equal content.
Component one is greater in the BJ order. The two bar-invariant
vectors have the required leading terms and span this weight
space of the vacuum module, since these are its only two
sequences of residues. Thus the corresponding block of the
radial matrix and the elementary exponents are
\[
 \begin{array}{c|cc|c}
     &D(A)&D(B)&\text{exponents}\\ \hline
 S(A)&1&0&(0)\\
 S(B)&z&1&(0,1)\\
 S(C)&0&z&(1)
 \end{array}
\]
by Corollaries~\ref{cor:field} and~\ref{cor:gram}. The dimensions
of $S(A),S(B),S(C)$ are $1,2,1$ respectively.

One can also recover the entire displayed block directly from
the original forms. Use $U,V,Z$ and $\delta_v,\epsilon_v,\xi_v$
from Section~\ref{subsec:cellinput}. Write $c_{ij}=U^iVU^j$
for $i,j\in\{0,1\}$. In the layer of $B$, one has
$VUV=\xi_v V$ modulo the lower ideal spanned by $Z,UZ$.
The coefficient of $c_{il}$ in $c_{ij}c_{kl}$ is therefore
the $(j,k)$ entry of
\[
 G_B=\begin{pmatrix}
       \epsilon_v&\xi_v\\
       \xi_v&\delta_v\xi_v
     \end{pmatrix},
 \qquad
 \det G_B=\xi_v(v^4+v^{-4}).
\]
Also $G_A=(\delta_v)$ and $G_C=(-\epsilon_v\xi_v)$, since
$ZV=\epsilon_v Z$ and $Z^2\equiv-\epsilon_v\xi_v Z$
modulo the span of $UZ$. Here $q=v^2=\mathrm i(1+t)$, so
$\xi_v=q+q^{-1}=2\mathrm i t+O(t^2)$, whereas $\delta_v$,
$\epsilon_v$ and $v^4+v^{-4}$ are units.
This gives the last column of the table.

For the simple labels, take the left basis of $B$ given by
$c_{00},c_{10}$ with fixed second index. The matrices of $U,V$
in this basis are
\[
 \begin{pmatrix}0&0\\1&\delta_v\end{pmatrix},\qquad
 \begin{pmatrix}\epsilon_v&\xi_v\\0&0\end{pmatrix}.
\]
On reduction, the second vector spans $J^1S(B)$ with character
$(\delta_v,0)$, hence affords $D(A)$. The quotient affords
$D(B)$ with character $(0,\epsilon_v)$, which is also the
character of $S(C)$. Thus both entries $z$ follow from the
multiplication pairing itself.
\end{example}

\begin{proposition}[Comparison on the original lattices]\label{prop:original}
Take $r,\theta$ from Lemma~\ref{lem:choice}. Let $E$ be a field containing $\QQ(\chi(\Gamma))$.
Suppose $A\to E[[t]]$ is a ring homomorphism whose
reduction induces the prescribed character in $E$.
Assume the logarithmic coordinates \eqref{eq:xy} have order $h$
and direction $[1:\theta]$. Then the specialized original
cell modules over $E[[t]]$ and those of the universal chamber
datum on the same arc are isomorphic with their filtrations.
Their layer polynomials are $d^s_{\lambda\mu}(z^h)$.
\end{proposition}
\begin{proof}
The two Hecke algebras over $E[[t]]$ have the same presentation.
The element $q$ is nonconstant, and $\rho=q^l$ would force both
$l\equiv m\bmod e$ by reduction and $l=\theta$ by the initial
terms of the logarithms. This contradicts $m<\theta<m+e$.
Consequently all the interpolation differences in
Lemma~\ref{lem:labels} remain nonzero in $E((t))$.
The generic algebra is split semisimple, and the generic blocks
of the two cellular data have identical labels. Theorem~6.9 of
\cite{ZhangSemicont} and Lemma~\ref{lem:choice} supply the same
order $\unlhd_r$. Apply Corollary~\ref{cor:two-cell} over $E[[t]]$
and then Theorem~\ref{thm:arcs}. This argument compares the
pairings by multiplication in their saturated layers. It applies
also when the map from the universal Laurent ring to $A$ has
a kernel.
\end{proof}

\subsection{A normalized valuation for each order}

Set $F=\QQ(\chi(\Gamma))\subset k$ and write $\ell$ for a
functional furnished by Lemma~\ref{lem:choice}. Choose a
$\ZZ$-basis $g_1,\ldots,g_N$ of $\Gamma\cap\ker\ell$, where
$N=\operatorname{rank}\Gamma-1$. Since $\ell(a)=1/2$, the
vectors $a,g_1,\ldots,g_N$ form a rational basis. Define
$\ell_i$ by $\ell_i(a)=0$ and $\ell_i(g_j)=\delta_{ij}$.
For any integer $h\ge1$, consider
\begin{equation*}\tag{9.1}\label{eq:embedding}
 \iota_h(X^\gamma)=
 \chi(\gamma)(1+t^h)^{\ell(\gamma)}
    \exp\!\left(\sum_{i=1}^{N}\ell_i(\gamma)t^{h+i}\right).
\end{equation*}
Rational powers are expanded with constant term one. When
$N=0$ the exponential factor is one.

\begin{lemma}[Embedding and value group]\label{lem:embed}
The assignment \eqref{eq:embedding} embeds $K$ in $F((t))$.
The restricted $t$-adic valuation has center $P$ on $A$ and
residue field $F$. Its value group is $\ZZ$ for $h=1$.
If $\operatorname{ht}P\ge2$, one ordering of the basis vectors
$g_i$ gives value group $\ZZ$ for every $h\ge1$.
\end{lemma}
\begin{proof}
The images are units of $F[[t]]$ and are multiplicative in
$\gamma$. For injectivity we extend the growth argument of
\cite[Corollary~8.10]{ZhangEarlier}. Embed $F$ in $\CC$.
Group the terms in a nonzero Laurent sum according to the
polynomial $P_\gamma(t)=\sum_i\ell_i(\gamma)t^{h+i}$.
Inside one group, distinct exponents $\gamma$ have distinct
$\ell(\gamma)$ since $\ell,\ell_1,\ldots,\ell_N$ separate
points. The coefficient of $\exp(P_\gamma(t))$ is a sum of
distinct rational powers of $1+t^h$ with nonzero constant
coefficients. At positive real infinity it is asymptotic to its
term with largest exponent. Among the finitely many real
polynomials $P_\gamma$ choose the largest by comparison of
coefficients starting with the highest degree. Its exponential
dominates every other exponential times any power of $t$, since
the differences are nonconstant. The sum cannot vanish
identically. A formal identity at zero would extend analytically
along the positive real axis, giving a contradiction.
Thus $\iota_h$ extends to the asserted field embedding.

The inverse image $\mathscr V_h=\iota_h^{-1}(F[[t]])$ contains
$A$, with residue map $\chi$ there. Its residue field is a
subfield of $F$ containing $\QQ$ and all $\chi(\gamma)$, hence
equals $F$. We have
\[
     \iota_h(q)=\zeta(1+t^h),\qquad
     \ord_t \iota_h(q^e-1)=h .
\]
This proves the claim about the value group for $h=1$.

Now suppose $\operatorname{ht}P\ge2$. Equation~\eqref{eq:height}
gives $\operatorname{trdeg}_{\QQ}F<N$. Thus the $N$ nonzero
elements $y_i=\chi(g_i)$ are algebraically dependent.
Choose a nonzero polynomial $H\in\QQ[T_1,\ldots,T_N]$ of least
total degree among those vanishing at $y=(y_i)$.
In characteristic zero at least one partial derivative is a
nonzero polynomial, and by minimality it does not vanish at $y$.
Reorder the basis and the variables before defining
\eqref{eq:embedding} so that $\partial_1 H(y)\ne0$.
Since $\iota_h(X^{g_i})=y_i\exp(t^{h+i})$, we obtain
\[
 \iota_h\!\left(H(X^{g_1},\ldots,X^{g_N})\right)
       =y_1\,\partial_1 H(y)t^{h+1}+O(t^{h+2}).
\]
The value group in $\ZZ$ contains $h$ and $h+1$.
This proves the claim with the same ordering for all $h$.
\end{proof}

\begin{theorem}[Simultaneous realization]\label{thm:uniform}
For the data of \eqref{eq:bjcharge} there is a compatible
valuation ring with residue field $F$ for which the original
Jantzen layers are semisimple and the Bonnaf\'e--Jacon formula
holds simultaneously in all admissible ranks.
If $\operatorname{ht}P\ge2$, for every integer $h\ge1$ the
ring $\mathscr V_h$ of Lemma~\ref{lem:embed} gives semisimple
layers and
\begin{equation*}\tag{9.2}\label{eq:realization}
 \sum_{i\ge0}[J^i_{\mathscr V_h} S(\lambda)/
       J^{i+1}_{\mathscr V_h}S(\lambda):D(\mu)]z^i
       =d^s_{\lambda\mu}(z^h)
\end{equation*}
for all these ranks and labels.
\end{theorem}
\begin{proof}
Use $h=1$ in general and arbitrary $h$ when the height is at
least two. Choose the basis as in Lemma~\ref{lem:embed}.
The coordinates of \eqref{eq:embedding} satisfy
\[
 x=\log(1+t^h)=t^h+O(t^{h+1}),\qquad
 y=\theta x+2\sum_{i=1}^N\ell_i(b)t^{h+i}.
\]
They have the prescribed direction. Proposition~\ref{prop:original}
applies over $F[[t]]$. By the value group computation,
a uniformizer of $\mathscr V_h$ maps to a unit times $t$.
Smith bases over $\mathscr V_h$ therefore give Smith bases over
$F[[t]]$ with unchanged exponents and the same reductions.
The image of the filtration over the valuation ring is exactly
the filtration just computed on the arc. The inclusion $F\subset k$
preserves the layers and their simple constituents by
Corollary~\ref{cor:field} and its proof.
The choices in \eqref{eq:embedding} depend only on the ordered
weights, the character and $h$. The proof of
Theorem~\ref{thm:arcs} has no bound on the rank. This proves
\eqref{eq:realization} and part~(3) of Theorem~\ref{thm:intro}.
\end{proof}

\roomfor{14}
\begin{example}[Two consecutive values]\label{ex:consecutive}
Let $\Gamma=\ZZ a\oplus\ZZ b$, with an order for which $0<b<a$.
Set $\chi(a)=\chi(b)=\mathrm i$, $e=2$ and $m=0$.
Here $F=\QQ(\mathrm i)$ and $\operatorname{ht}P=2$.
Choose $\theta=1/2$, $g_1=2b-a$, so $\ell(b)=1/4$ and
$\ell_1(b)=1/2$. The two images are
\[
 X^a\longmapsto \mathrm i(1+t^h)^{1/2},\qquad
 X^b\longmapsto \mathrm i(1+t^h)^{1/4}\exp(t^{h+1}/2).
\]
Since $\chi(g_1)=\mathrm i$, take $H(T)=T^2+1$. Then
$\iota_h(H(X^{g_1}))=1-\exp(2t^{h+1})$.
We use the rank-one labels of Example~\ref{ex:rankone}.
Here the direction has slope $1/2$ for every $h$, whereas
the order of the arc varies with $h$.
\[
\begin{array}{c|ccc|c}
h & \ord_t(q^2-1)&\ord_t H(X^{g_1})&\ord_t(1-\rho)
       &p^{\mathscr V_h}_{\lambda_-,\lambda_+}(z)\\ \hline
1&1&2&1&z\\
2&2&3&2&z^2\\
3&3&4&3&z^3
\end{array}
\]
The quotient $H(X^{g_1})/(q^2-1)$ is a uniformizer in each case.
Thus the larger degrees persist after normalizing the valuation
on the parameter field.
\end{example}

\subsection{When every choice gives the formula}

\begin{theorem}[Criterion for independence of the valuation]\label{thm:criterion}
Fix an admissible rank under \eqref{eq:bjcharge}. All compatible
valuation rings give the same matrix of layer multiplicities
if and only if $\operatorname{ht}P=1$ or $k\Hh_n$ is semisimple.
In either case the matrix is $(d^s_{\lambda\mu}(z))$.
\end{theorem}
\begin{proof}
The prime $P$ contains $q^e-1\ne0$, so its height is positive.
If $\operatorname{ht}P=1$, then $A_P$ is a DVR by
\eqref{eq:height}. Every compatible ring contains $A_P$ and
its maximal ideal contracts to $PA_P$. A uniformizer of $A_P$
must have positive value and each unit has value zero.
Writing elements of $K^\times$ as units times powers of the
uniformizer proves equality of the valuation rings.
If $k\Hh_n$ is semisimple, each specialized cellular form is
nondegenerate by \cite[Theorem~3.8]{GL}. Its determinant is a
unit over every compatible ring. Only the degree-zero layer
occurs. In both cases the common matrix is determined by
Theorem~\ref{thm:uniform}.

Conversely, suppose the height is at least two and $k\Hh_n$ is
not semisimple. Some cell form degenerates by the same criterion.
Its generic form is nondegenerate, so at least one elementary
exponent over $\mathscr V_1$ is strictly positive and finite.
A nonzero positive layer has a simple constituent. For that
pair $\lambda,\mu$ the polynomial $d^s_{\lambda\mu}(z)$ is
nonconstant. Substitution of $z^2$ changes its degree, and
\eqref{eq:realization} gives different answers for
$\mathscr V_1$ and $\mathscr V_2$. This proves the criterion
and completes the proof of Theorem~\ref{thm:intro}.
\end{proof}

\begin{example}[The role of the coefficient group]\label{ex:height}
If $a,b$ generate $\Gamma$, then both of their character values
are algebraic. Thus $\operatorname{ht}P=\operatorname{rank}\Gamma$.
In Example~\ref{ex:integer} the single compatible ring is
$A_P$, even though a positive layer occurs. Enlarge that group
by a generator $g$ independent of $a$, and extend the order, for
example lexicographically with the $a$-coordinate first.
If $\chi(g)=1$, the height becomes two. In rank two,
the two entries $z$ in the displayed block of
Example~\ref{ex:integer} can simultaneously become $z^h$ for
any $h\ge1$. If $\chi(g)$ is transcendental over
$\QQ(\chi(a))$, the height stays one. The specialized Hecke
parameters have not changed in these three cases.
\end{example}

\subsection{The endpoints of the charge convention}

Two restrictions in the formulation of the main theorem merit
explanation. The first concerns the ordered group in
\cite[\S\S1, 4.5]{BJ}. An upper bound $b<Na$ for some
integer $N$ suffices for the existence of $p$ in \eqref{eq:bjcharge}.
Indeed there is then a largest integer $p$ with $(d+pe)a<b$.
Equality at the upper endpoint would give
$\chi(b)^2=\zeta^d$, contrary to $\chi(b)^2=-\zeta^d$.
In a general total order an upper bound of this kind may fail.

\begin{example}[An unbounded weight]\label{ex:lex}
Order $\Gamma=\ZZ^2$ lexicographically, with the first coordinate
compared first, and let $a=(0,1)$, $b=(1,0)$. Then $b>Na$ for
every integer $N$. Every finite rank is asymptotic, but there is
no integer $p$ in \eqref{eq:bjcharge}.
\end{example}

\roomfor{9}
\begin{corollary}[A stable convention at a fixed rank]\label{cor:stable}
Suppose $e\ge2$ and $b>Na$ for all positive integers $N$.
Fix $n$ and take any $m\equiv d\bmod e$ with $m\ge n$.
Through degree $n$ the vacuum canonical labels and coefficients
for $(m,0)$ are independent of this choice. At rank $n$ the
corresponding formula is realized by a compatible valuation.
\end{corollary}
\begin{proof}
Use the separated-charge observation of \cite[\S2.5]{Fayers}
in the node convention of Section~\ref{subsec:klprelim}.
At a bipartition $(\lambda^{(1)},\lambda^{(2)})$ of size less than $n$,
\[
         m-|\lambda^{(1)}|>|\lambda^{(2)}|.
\]
Hence every node in the first component relevant to a lowering
operator is above every such node in the second. Increasing $m$
by $e$ preserves the comparison and every residue. Identifying
the standard vectors, the divided-power words on the vacuum
through degree $n$ are therefore the same. They span the
highest-weight component in these degrees and the bar fixes
each word. Thus the bar on this component, the integral lattice
and the leading-term condition for its canonical vectors agree.
This uses only the vacuum submodule. Compare the full Fock-space
stabilization of \cite[Theorem~5.2]{YvonneStable}.

The weights $a,b$ are rationally independent, and the asymptotic
datum at this rank permits $r=m$ by \cite[\S4.2]{BJ}.
Take $\theta=m+1/2$. These choices satisfy
\eqref{eq:choices}, give the correct order and admit the required
functional. The proof of Proposition~\ref{prop:original} and
the construction \eqref{eq:embedding} with $h=1$ now apply
at this rank. This is a separate convention for the case in
which the finite charge of \eqref{eq:bjcharge} is unavailable.
\end{proof}

The second restriction concerns root order. The notation in
\cite[\S1]{BJ} allows $e=1$, whereas the canonical vectors
of Section~\ref{subsec:klprelim} use $e\ge2$.
In characteristic zero at $e=1$ the specialization in that paper
gives $q=\rho=1$. The two cyclotomic roots coincide.

\begin{example}[Why a single residue does not suffice]\label{ex:eone}
In rank two at $q=\rho=1$, imposing $Y_1=1$ gives the quotient
$k\mathfrak S_2$ of the cyclotomic presentation. Its trivial
and sign characters give two distinct simples of the original
algebra. A literal single-residue interpretation in which the
vacuum module is generated by one lowering operator $f_0$
has degree two spanned by the single vector $f_0^2|0\rangle$.
Such a rule cannot supply the columns required by
\cite[(2.4) and \S2.3]{BJ}. The $e=1$ specialization would
therefore require a separate choice of a representation and
of its canonical labels.
\end{example}

\end{document}